\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,mathtools,amssymb,amsthm}
\usepackage[a4paper,margin=1.06in,includehead,headheight=15pt,headsep=16pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usepackage[colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
pdftitle={Uniform counting in Thue and Thue--Mahler inequalities}]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\vol}{\operatorname{area}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\bv}{\mathbf v}
\newcommand{\bw}{\mathbf w}
\newcommand{\bx}{\mathbf x}
\newcommand{\pos}[1]{\bigl(#1\bigr)_+}
\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{mainthm}{Theorem}

\newcommand{\Hm}{H_{*}}
\newcommand{\G}{\mathcal G}
\newcommand{\mS}{m_{F,S}}
\definecolor{ink}{RGB}{0,85,94}
\definecolor{rust}{RGB}{164,68,20}
\title[Uniform counting in Thue and Thue--Mahler inequalities]{Uniform counting in Thue and Thue--Mahler inequalities}
\author{Khai-Hoan Nguyen-Dang}
\date{}
\begin{document}

\begin{abstract}
Let $F$ be an integral binary form of degree $n\ge3$ with $s+1$ nonzero coefficients, nonzero discriminant and no rational linear factor. We prove that the number of integer points in $0<|F(x,y)|\le h$ differs from the area by $O(sh^{1/n})$, with an absolute constant. This order is sharp for every degree and number of terms. The resulting upper bound gives both improvements proposed
by Mueller and Schmidt from 1988. For primitive pairs we settle their height conjecture. If $n\ge2s$ and $h\le H^{1-s/n-\rho}$, where $H$ is the coefficient height and $\rho>0$, the count is $O(s(1+\rho^{-1}))$; the conjecture fails for every $s<n<2s$. At the critical power
$H^{1-s/n}$ the maximal count for heights up to $X$ has order $\log\log X$ for $n>2s$ and $\log X$ for $n=2s$, with $n$ fixed. Moreover, for the Thue--Mahler inequality the error is $O_{n,t}(h^{1/n})$, uniformly in the form and the $t$ prescribed primes. 
\end{abstract}
\maketitle

\section{Introduction}

Let
\[
 F(X,Y)=\sum_{i=0}^n a_i X^iY^{n-i}\in\Z[X,Y],\qquad n\ge3.
\]
Unless otherwise stated, $\disc F\ne0$ and $F$ has no rational linear factor. In particular $a_0a_n\ne0$. Irreducibility in this paper is over $\Q$. Put
\[
 s+1=\#\{i:a_i\ne0\},\qquad H=H(F)=\max_i|a_i|,\qquad
 B=h^{1/n}\quad(h\ge1).
\]
For $\bx=(x,y)$ write
\[
 Z_F(h)=\#\{\bx\in\Z^2:0<|F(\bx)|\le h\},\qquad
 A_F=\vol\{\bx\in\R^2:|F(\bx)|\le1\}.
\]
We count ordered pairs with both signs. Let $P_F(h)$ count only
primitive pairs, those with $\gcd(x,y)=1$. A primitive \emph{form}
has coprime coefficients. Implied constants without subscripts are
absolute.

\subsection*{The discrepancy}
For irreducible $F$, Thue's theorem \cite{Thue} gives finiteness,
and Mahler \cite{Ma} proved
$Z_F(h)=A_F B^2+O_F(h^{1/(n-1)})$.
Our first result is uniform in the coefficients, the degree and
the level.

\begin{mainthm}\label{main}
We have
\begin{equation}\label{discest}
 Z_F(h)=A_F B^2+O(sB).
\end{equation}
For every $n\ge3$, $1\le s\le n$ and $h\ge1$, there is an
irreducible form of degree $n$ with $s+1$ terms for which
$Z_F(h)-A_F B^2\ge sB/4$.
\end{mainthm}

Bean's isoperimetric inequality \cite{Bean} gives
$A_F\le3\mathrm B(1/3,1/3)|\disc F|^{-1/(n(n-1))}$,
where $\mathrm B$ is the beta function. In particular
\begin{equation}\label{bound}
 Z_F(h)\ll sB+|\disc F|^{-1/(n(n-1))}B^2\ll s h^{2/n}.
\end{equation}
Section~\ref{appr} gives a short proof of \eqref{bound} independent
of the discrepancy argument.

The problem of replacing the degree by the number of terms goes back
to Siegel \cite{Si}. Mueller and Schmidt \cite[pp.~207--209]{MS}
explain the distinction between an equation with arbitrary right side and
an inequality. At $h=1$, Bombieri and Schmidt \cite{BS}
proved the bound $O(n)$ for irreducible forms. Schmidt \cite{Sc}
obtained $O(\sqrt{ns}\,B^2(1+\log B))$ for the inequality and asked to
remove the logarithm. Mueller and Schmidt \cite[Theorem~1, p.~209]{MS}
proved $O(s^2B^2(1+\log B))$. They proposed replacing $s^2$ by $s$
and asked whether the logarithm was necessary. Their Theorem~3 gives
an area estimate for $n\ge4s$ with a term of order $h^{1/(n-2s)}$.

Thunder \cite{Thu} replaced the logarithmic loss in Schmidt's
bound by a factor $1+\log\log(3h)/\log n$ and saved a power
of $|\disc F|$ in the term of order $B^2$. Saradha and Sharma
\cite{SSa,SSb} improved the dependence on $s$ under conditions on
the exponents or the coefficients. Their recent work \cite{SS}
gives explicit bounds. Akhtari and Bengoechea \cite{AB} treated right sides
small relative to the discriminant, obtaining $P_F(h)\ll s$ when
$n>s^2$ in the range of \cite[Theorem~1.1]{AB}. Bengoechea
\cite[Theorem~1.1]{Ben} proved $Z_F(h)\ll sB^2$ for irreducible
forms with $|\disc F|>(n(n-1))^{8n(n-1)}$. For a survey and further
results see Knapp \cite[Chapter~2]{Kn}. In \eqref{bound} the
dependence on $s$ occurs only in the term of order $B$, and the
estimate holds without any lower bound on $|\disc F|$ beyond
nonvanishing.

\subsection*{The height conjecture}
Mueller and Schmidt \cite[p.~210]{MS} conjectured that for irreducible
forms the condition
\begin{equation}\label{hrange}
 h\le H^{1-s/n-\rho},\qquad \rho>0,
\end{equation}
implies $P_F(h)\ll_{s,\rho}1$. See also \cite[p.~1689]{AB} and
\cite[Conjecture~2.6]{Kn}.

The coefficient height is measured in the coordinates in which
the terms are counted. A unimodular substitution preserves the number
of primitive solutions, but it may increase both the height and the
number of terms. The obstruction comes from making the height
large while forcing a block of coefficients to vanish.

\begin{mainthm}\label{primitive}
If $n\ge2s$, then \eqref{hrange} implies
\[
 P_F(h)\ll s(1+\rho^{-1}).
\]
At the endpoint, for fixed $n\ge 2s$ and $X$ sufficiently large,
\begin{equation}\label{endpt}
 \max_{H(F)\le X}P_F\big(H(F)^{1-s/n}\big)\asymp_n
 \begin{cases}
 \log\log X & (n>2s),\\
 \log X & (n=2s).
 \end{cases}
\end{equation}
The maximum is over forms of degree $n$ with $s+1$ terms satisfying
the standing hypotheses. The lower bounds hold even among primitive
irreducible forms.

For every $s<n<2s$ there is a $\rho>0$ and there are primitive
irreducible forms of arbitrarily large height with $s+1$ terms for which
$P_F(H^{1-s/n-\rho})\gg_n H^{2\rho/n}$.
\end{mainthm}

For $s=n$ the hypothesis
\eqref{hrange} forces $H=h=1$, so \eqref{bound} suffices.
Section~\ref{counter} gives a uniform
estimate throughout the transition to \eqref{endpt} and an explicit
choice of $\rho$ in the counterexamples. The threshold has a simple
explanation. At the critical level the intervals containing solutions
with denominator about $X$ have length $O(X^{-n/s})$, while distinct
reduced fractions are separated by $\gg X^{-2}$. The exponents
agree precisely at $n=2s$.

For earlier work on binomials and trinomials see \cite{Mu,Tri}.
For the equation $|F(x,y)|=1$, see Thomas \cite{Thomas} and
Knapp \cite{Kn2} on trinomials and Grundman and Wisniewski \cite{GW}
on tetranomials. The trinomial results summarized
in \cite[p.~210]{MS} assume $n\ge9$ in their original formulation
\cite[Theorems~2 and~3]{Tri}. A cubic trinomial already gives a
counterexample to the height conjecture.

For an integer $a\ge49$ put
\[
 G(U,V)=V^3+6(U-aV)U^2,\qquad
 V=Y-2a^2X,\quad U=X+aV.
\]
The change has determinant one, and $G(1,V)$ is Eisenstein at $2$.
The coefficient of $XY^2$ cancels, leaving
\begin{equation}\label{onecube}
 F(X,Y)=G(U,V)=Y^3+12(a-a^4)X^2Y+(16a^6-24a^3+6)X^3.
\end{equation}
In particular $a^6\le H\le16a^6$. For $1\le j\le\sqrt a/7$, set $U=1$, $V=-j$.
The corresponding pairs $(1+aj,\,2a^2(1+aj)-j)$ are positive and primitive.
They satisfy
\[
 0<6(1+aj)-j^3=F(1+aj,\,2a^2(1+aj)-j)
 \le 6+6a^{3/2}/7\le a^{3/2}\le H^{1/4}.
\]
This gives $\gg H^{1/12}$ primitive solutions with $\rho=1/12$ in
\eqref{hrange}, since $1-2/3-1/12=1/4$.

\subsection*{Prescribed primes}
Let $S=\{\infty\}\cup S_0$, where $S_0$ is a set of $t$ rational primes.
Use $|z|_p=p^{-v_p(z)}$ with $v_p(p)=1$ and write $|z|_S=\prod_{v\in S}|z|_v$.
For a nonzero integer this removes the prime power factors supported on $S_0$.
Let $U_p=\Z_p^2\setminus p\Z_p^2$ with Haar measure on $\Z_p^2$ of total mass one.
Define
\[
 \begin{split}
 Z_{F,S}(h)&=\#\{\bx\in\Z^2:\bx\in U_p\ (p\in S_0),\quad 0<|F(\bx)|_S\le h\},\\
 \sigma_{F,S}&=A_F\prod_{p\in S_0}\int_{U_p}|F(\bx)|_p^{-2/n}\,d\bx .
 \end{split}
\]
The $S$-integers are the rationals with denominator supported on
$S_0$. Every nonzero pair of $S$-integers can be multiplied by an
$S$-unit to give an integral pair primitive at the prescribed primes,
unique up to sign. We count both signs and impose no primitivity
elsewhere. For fixed finite components $\bx_p\in U_p$ with
$F(\bx_p)\ne0$, the real region has area
$A_FB^2\prod_{p\in S_0}|F(\bx_p)|_p^{-2/n}$, which explains the
normalization of the main term.

\begin{mainthm}\label{adelic}
For every set of $t$ primes,
\begin{equation}\label{Ceq}
 \sigma_{F,S}\ll_{n,t}1,\qquad
 Z_{F,S}(h)=\sigma_{F,S}B^2+O_{n,t}(B).
\end{equation}
The constants are effective and independent of the coefficients
and the primes. Both estimates extend to forms with multiple roots
provided $F$ has no rational linear factor and $\sigma_{F,S}<\infty$.

For every $n\ge3$, $1\le s\le n$, $h\ge1$ and $S_0$ there is an
irreducible form of degree $n$ with $s+1$ terms for which
\[
 Z_{F,S}(h)-\sigma_{F,S}B^2\ge \frac{sB}{8\cdot6^t}.
\]
\end{mainthm}

The uniformity includes primes of bad reduction and primes at which
$F$ has a projective zero over $\Q_p$. In the latter case, approximating a
local zero in a chart with one coordinate equal to $1$ gives
primitive integral pairs on which $v_p(F)$ is arbitrarily large.
Proposition~\ref{minimum} refines \eqref{Ceq} in terms of the least
represented value of $|F|_S$. Proposition~\ref{adelicdisc} gives
a second volume estimate in terms of $|\disc F|_S$.

Mahler \cite{Ma} proved an asymptotic formula for fixed data, recalled in \cite[Theorem~2.5]{EGS}.
For $S_0=\varnothing$, Thunder treated cubic inequalities \cite{Cubic}
and developed a theory of decomposable forms \cite{Thunder,Thunder1,Thunder2}.
In odd binary degree the corollary on p.~273 of \cite{Thunder2}
gives an error $O_n(h^{2/(n+1)})$. Immediately after the corollary,
Thunder asks to remove a restriction on the form in the corresponding
upper bound. Theorem~\ref{adelic} gives the unrestricted bound in two
variables for forms of finite type in his sense. Indeed finite type
in two variables means $A_F<\infty$ and no rational zero direction.

Liu \cite[Theorems~2.1.1, 2.1.3 and 5.0.3]{Liu} extended the theory
to several places. In the notation of Evertse, Gy\H ory and Stewart
\cite[pp.~158--159]{EGS}, the odd-degree estimate for binary forms
with nonzero discriminant has error
$O_{n,S}(h^{2/(n+1)}(1+\log h)^{2n(t+1)})$.
They point out the missing uniform error estimate in even degree
over $\R$ and ask whether the constants for several places can
be made independent of the prime sizes. Formula \eqref{Ceq} treats
both questions.

\subsection*{Sharpness}
One construction works in both Theorems~\ref{main} and~\ref{adelic}.
Fix $n,s,h,S_0$ and set $P=\ell\prod_{p\in S_0}p$ with $\ell$ a prime
outside $S_0$. Put
\[
 F_P(X,Y)=Y^n+P X^{n-s+1}\prod_{j=1}^{s-1}(X-jY).
\]
There are exactly $s+1$ terms, and $F_P(1,Y)$ is Eisenstein at $\ell$.
Its discriminant is a nonconstant polynomial in $P$, since it vanishes
at zero and is nonzero here. Thus $A_{F_P}\to0$ as $\ell\to\infty$
by Bean's inequality. For $p\in S_0$ and $(x,y)\in U_p$ we have
$v_p(F_P(x,y))=0$ if $y$ is a unit and $1$ otherwise. Hence
$\sigma_{F_P,S}\to0$ as well.

On each of the $s$ lines spanned by $(j,1)$, $0\le j<s$, both signs of
every multiple $1\le k\le B$ prime to $\prod_{p\in S_0}p$ are counted.
By inclusion--exclusion the number of such positive $k$ is at least
$2^{-t}B-2^t$. For $B\ge2\cdot4^t$ this is at least $B/2^{t+1}$.
For smaller $B$ we can always take $k=1$. Thus there are at least
$B/(2\cdot4^t)$ admissible positive multiples in either case.
Choosing $\ell$ large enough that $\sigma_{F_P,S}B^2<sB/(2\cdot4^t)$
proves the asserted lower bounds, including that of
Theorem~\ref{main} on taking $S_0=\varnothing$.

\subsection*{Outline of the paper}
In Section~\ref{appr} we sum the logarithmic gains in rational
approximation over the separation bound for fractions. A sector
estimate limits the sum to $s$ roots when the form is sparse.
This gives \eqref{bound} by a spacing argument.

The discrepancy requires a further step. In Section~\ref{lattice}
we cut the region into pieces on which a linear change of variables
shortens the boundary. The error on each piece depends on the
shortest vector of the transformed lattice. We count the pieces
with a short vector over all scales at once. An unusually small
denominator forces almost all the roots into a small disk. Only
one such fraction can occur in each chart. The zeros of $F(t,1)$
and its derivative control how often it occurs.

Section~\ref{counter} compares interpolation on short intervals with
the spacing of fractions. Continued fractions give the examples at
the critical exponent. To construct the counterexamples below it we
prescribe a block of vanishing coefficients by repeated integration.

In Section~\ref{places} we express the local conditions as signed
sums of lattice conditions. This gives infinitely many real counting
problems. We order the resulting forms by their least represented
value. A change of basis at the finite primes bounds the number of
forms with small minimum, and a saving in the real discrepancy makes
the errors summable. Appendix~\ref{ratapp} computes the secondary
term contributed by rational linear factors.

\section{Rational approximations at several scales}\label{appr}
We first bound the size of all but $O(s)$ primitive solutions.
A good approximation to one root forces the denominator of the next
approximation to grow. Summing the logarithms of these increases
will allow us to account for all the roots at once.

Write
\[
 f(t)=F(t,1)=a_n\prod_{j=1}^n(t-\alpha_j),\qquad
 M=M(F)=|a_n|\prod_{j=1}^n\max(1,|\alpha_j|).
\]
The elementary symmetric functions and Jensen's formula give the
usual comparison of the Mahler measure with the height. We shall use
\begin{equation}\label{mah}
 2^{-n}H\le M\le (n+1)H,\qquad L=n+\log M+\log h .
\end{equation}
Write $\log^+u=\log\max(1,u)$, $v_+=\max(v,0)$ and
$\|\bx\|_\infty=\max(|x|,|y|)$. Signed permutations of the variables
preserve $M,H$ and $s$. Apart from the primitive points on the axes,
we may therefore work in $1\le x\le y$ and put $t=x/y$.

\subsection{Angular counting}
We recall the sector bound of Hayman \cite{Hay}, in the form of
Hrube\v{s} \cite[Theorem~1.3]{Hr}. For $0<\theta\le\pi$,
\begin{equation}\label{angle}
 \#\{j:|\arg\alpha_j|\le\theta\}\le s+n\theta/\pi.
\end{equation}
For completeness, choose a generic angle $\theta$. The polynomial
$\operatorname{Im}f(re^{i\theta})$ in $r$ has at most $s$ nonzero terms,
since the constant term of $f$ is real. By Descartes' rule it has
at most $s-1$ positive zeros. Between crossings of the real axis the
argument changes by at most $\pi$, giving at most $s\pi$ in absolute
value along each ray.
Apply the argument principle in the sector between the rays of angles $\pm\theta$, letting
the inner radius go to zero and the outer one to infinity. The outer arc
contributes $2n\theta$ in the limit. A limit from above includes roots on
the rays, and the case $\theta=\pi$ is automatic.

Order the roots by nondecreasing $|\arg\alpha_j|$, taking principal
arguments. If $j>s$, then
$|\arg\alpha_j|\ge\pi(j-s)/n$. For $t\ge0$,
\[
 \frac{|t-\alpha_j|}{\max(t,|\alpha_j|)}\ge\frac{j-s}{n}.
\]
Indeed, for angles up to $\pi/2$ the ratio is at least the sine of
the angle, and for larger angles it is at least one. Multiplying
and using $(n-s)!/n^{n-s}\ge n!/n^n$ gives
\begin{equation}\label{angloss}
 \prod_{j>s}\frac{|t-\alpha_j|}{\max(t,|\alpha_j|)}\ge e^{-n}.
\end{equation}

\subsection{Summing the gaps}
For $\alpha\in\C$ and $0\le t\le1$ put
\[
 u_\alpha(t)=\log^+\frac{\max(1,|\alpha|)}{|t-\alpha|},
 \qquad u_j(t)=u_{\alpha_j}(t),
\]
allowing $+\infty$ at a root. Fix $\alpha$ and a set of distinct reduced
fractions $t=x/y\in(0,1]$ with $y\le Y$, where $Y\ge1$. After omitting
at most one fraction we have
\begin{equation}\label{tel}
 \sum_t\pos{u_\alpha(t)-\log(8y^2)}\le\log Y .
\end{equation}
Indeed, consider only the fractions with positive summand, in order
of nondecreasing $u_\alpha(t)$. For any such $t$,
$|t-\alpha|<\max(1,|\alpha|)/8$, so $|\alpha|\le8/7$.
Two consecutive fractions satisfy
\[
 \frac1{yy'}\le |t-t'|\le4\exp(-u_\alpha(t)).
\]
Thus $u_\alpha(t)-\log(8y^2)\le\log(y'/y)$. Delete the last
fraction and telescope. For several roots we may delete the union
of their exceptional fractions, since all summands are nonnegative.

\subsection{Very large solutions}
\begin{lem}\label{far}
There is an absolute $C_0$ such that at most $O(s)$ primitive solutions
of $0<|F(x,y)|\le h$ have $\log\|\bx\|_\infty>C_0L$.
\end{lem}
\begin{proof}
For irreducible $F$ we use Mueller and Schmidt \cite[Proposition~1,
pp.~211--213]{MS}, see also \cite[Section~8.1, Proposition~8.1]{Ben}.
One may first remove the content, dividing $h$ by the same factor
and rounding down. This only decreases $L$, and there are no solutions
if the new level is zero. In the notation of \cite[(2.4)--(2.9)]{MS},
choose $a=1/40$, $b=1/20$.
Then $\lambda=\sqrt{2(n+a^2)}/(1-b)<0.87n$ for all $n\ge3$, and
\[
 \log R\ll\log^3 n,\quad
 \log C\ll n\log(2\sqrt n M)+\log R+\log h,\quad
 A\ll n+\log M.
\]
Thus $\log Y_L=(\log(2C)+\lambda(\log4+A))/(n-\lambda)\ll L$.
Their bound of $O(s)$ for the primitive solutions with
$\|\bx\|_\infty>Y_L$ proves the lemma in this case.

Now suppose $F$ is reducible. In the chart $0<t\le1$, write
$f=g_1g_2$ with $g_i\in\Z[t]$ nonconstant. The factors are coprime
over $\Q$ because $\disc F\ne0$.
Each has Mahler measure at most $M$ and coefficients at most $2^n M$ in modulus.
At a solution, $|g_i(t)|\le h/y^{\deg g_i}$, since the complementary homogeneous
factor takes a nonzero integer value. Inverting the Sylvester matrix gives
$U_1g_1+U_2g_2=\operatorname{Res}(g_1,g_2)\ne0$, with
$\deg U_i<n$ and coefficient bounds $n!(2^nM)^n$ by expansion of minors.
Thus $1\le 2n\cdot n!(2^nM)^n h/y$, whence
\begin{equation}\label{resheight}
 \log y\ll nL.
\end{equation}

Choose a closest root $\alpha_i$ to $t$. Then
\[
 |t-\alpha_i|\le 2^{n-1}|f(t)|/|f'(\alpha_i)|.
\]
Indeed $|\alpha_i-\alpha_j|\le2|t-\alpha_j|$ for $j\ne i$.
Hadamard's inequality on the Vandermonde determinant for the other $n-1$ roots gives
\[
 1\le\sqrt{|\disc F|}
 = |f'(\alpha_i)|\, |a_n|^{n-2}\!
 \prod_{\substack{j<k\\j,k\ne i}}|\alpha_j-\alpha_k|
 \le |f'(\alpha_i)|\, n^{(n-1)/2} M^{n-2}.
\]
It follows that $|t-\alpha_i|\le y^{-n}\exp(O(nL))\le y^{-9n/10}$
if $\log y>C_0L$ and $C_0$ is large enough. Since $t\ge1/y$,
the relative distance $|t-\alpha_i|/t$ is at most
$y^{1-9n/10}<\sin(\pi/n)$. Thus $|\arg\alpha_i|<\pi/n$, so
$i\le s$ by \eqref{angle}.
For two such fractions with the same closest root, $y\le y'$, separation gives
$y'\ge y^{9n/10-1}/2$. Here $n\ge4$, since there is no rational linear factor.
Thus $\log y$ grows by a factor at least $n/2$ at each step.
Together with \eqref{resheight}, this allows only an absolute
number of fractions per root.
\end{proof}

\subsection{The choice of coordinates}
Write $F_0$ for the original form, $H_0=H(F_0)$, and $s+1$ for its
number of terms. If $n\ge8s$, we keep $F=F_0$ and call the coordinates
\emph{sparse}. Otherwise take $F=F_0\circ A$ for $A\in\GL_2(\Z)$
minimizing $M(F)$ and call the coordinates \emph{reduced}. Existence
follows from \eqref{mah} and integrality. In reduced coordinates we can
count all $n<8s$ roots at a cost of $O(s)$, even if the substitution
has increased the number of terms. Signed permutations preserve
minimality.

To control the part of the approximation below the threshold in
\eqref{tel}, we use the discriminant. In arbitrary coordinates,
for $c\in[0,1]$ and $T>0$,
\begin{equation}\label{cluster}
 \sum_i\min(T,u_i(c))\le T+C\sqrt{T(n\log M+n^2)}.
\end{equation}
Indeed put $w_i=\max(1,|\alpha_i|)$ and $u_i=u_i(c)$. Since
$|\alpha_i-\alpha_j|\le4w_iw_j\exp(-\min(u_i,u_j))$ and
$|\disc F|\ge1$, we obtain
\[
 \int_0^\infty\binom{k(v)}2\,dv
 =\sum_{i<j}\min(u_i,u_j)\ll n^2+n\log M,
 \qquad k(v)=\#\{i:u_i>v\}.
\]
The left side of \eqref{cluster} is $\int_0^T k(v)\,dv$.
The bound follows from $k(v)\le1+\sqrt{2\binom{k(v)}2}$ and
Cauchy--Schwarz.

\begin{prop}\label{uniformtail}
All but $O(s)$ primitive solutions for $F_0$ satisfy
\begin{equation}\label{originalsize}
 \log\|\bx\|_\infty\ll 1+(\log H_0+\log h)/n .
\end{equation}
For the chosen form $F$, all but $O(s)$ primitive solutions satisfy
$\|\bx\|_\infty\le(2B)^{C_1}$ for an absolute $C_1$.
\end{prop}
\begin{proof}
Work in $1\le x\le y$ and let $L,M,u_j$ refer to the form in
the coordinates at hand. We keep $s$ fixed throughout. By
Lemma~\ref{far} we may discard $O(s)$ solutions and suppose
$\log y\le C_0 L$, since the number of terms in reduced coordinates
is at most $n+1=O(s)$. Fix a set $J$ of $O(s)$ indices and write
\[
 T=\log(8y^2),\qquad E_J(t)=\sum_{j\in J}(u_j(t)-T)_+ .
\]
Apply \eqref{tel} with $Y=e^{C_0L}$. After deleting at most $|J|$
more fractions, we get $\sum_t E_J(t)\le C_0|J|L$.
Thus $E_J(t)\ge cL$ for at most $O_c(s)$ fractions, for any fixed
$c>0$. We shall choose $J$ so that a large denominator forces this
inequality.

In sparse coordinates take $J$ to consist of the first $s$ roots in
angular order.
Since $u_j(t)\ge\log(\max(t,|\alpha_j|)/|t-\alpha_j|)$,
\eqref{angloss} gives
\begin{align*}
 \sum_{j\le s}(u_j(t)-T)_+
 &\ge \log\frac{|a_n|\prod_j\max(x,y|\alpha_j|)}{h}-sT-n\\
 &\ge \tfrac12\log M+(n/2-2s)\log y-\log h-O(n).
\end{align*}
Indeed the product including $|a_n|$ dominates both $M$ and
$|a_0|y^n$. Since $n/2-2s\ge n/4$, the last expression is
$\gg L$ as soon as $\log y>C_1\log(2B)$ for $C_1$ sufficiently
large. This gives both claims.

Suppose $n<8s$ and take all the roots. In either coordinate system,
$\sum_i u_i(t)\ge n\log y+\log M-\log h$. By \eqref{cluster},
\[
 \sum_i(u_i(t)-T)_+\ge
 (n-2)\log y-\log h-O(1)-O\big(\sqrt{(1+\log y)nL}\big).
\]
For $\log y>C L/n$ with $C$ sufficiently large this is
$\gg n\log y\gg L$, since $n-2\ge n/3$. This proves
\eqref{originalsize} in the original coordinates, and its analogue
with $H(F)$ in the reduced coordinates.

For the second assertion it now suffices to treat reduced coordinates
with $\log M>C_2n\log(2B)$ for a large absolute $C_2$, since
otherwise $L/n\ll\log(2B)$.
Take $z,w\in\Z$ with $xw-yz=1$, $|w|\le y$. The Mahler measure
of $F(xU+zV,yU+wV)$ is
\[
 |F(x,y)|\prod_i\max\left(1,\left|\frac{z-w\alpha_i}{x-y\alpha_i}\right|\right)
 \le 2^n h\prod_i\max\left(1,\frac1{y^2|t-\alpha_i|}\right)
\]
since $z-w\alpha_i=w(t-\alpha_i)-1/y$. The logarithm of the last
product is at most $E_J(t)+n\log 8$. Minimality now gives
\begin{equation}\label{redpay}
 \sum_i\pos{u_i(t)-\log(8y^2)}\ge\log M-\log h-O(n)\gg L.
\end{equation}
The bound for $E_J$ then gives the required $O(s)$ exceptions.
\end{proof}

\subsection{A short proof of the conjectured upper bound}
A spacing argument now gives both improvements to
\cite[Theorem~1]{MS} without estimating the lattice discrepancy.

\begin{cor}\label{quick}
In the original coordinates,
\[
 P_F(h)\ll A_FB^2+s\log(2B),\qquad Z_F(h)\ll A_FB^2+sB.
\]
\end{cor}
\begin{proof}
The counts and the area are unchanged by unimodular substitutions.
Work in the chosen coordinates. By Proposition~\ref{uniformtail} it remains to
count primitive solutions with $1\le x\le y\le (2B)^{C_1}$ in each chart.
For $Q\le y<2Q$ with $Q$ a power of two, the fractions are spaced by at least
$1/(4Q^2)$ and lie in
\[
 E_Q=\{t\in[0,1]:|f(t)|\le (B/Q)^n\}.
\]
By Descartes' rule applied to $f'$ in the sparse case, and by degree otherwise,
this set consists of $O(s)$ intervals, including singletons. Hence the count
is at most $O(s)+4Q^2|E_Q|$. The first terms sum to $O(s\log(2B))$.
For the others sum first at fixed $t$, using the geometric series,
\[
 \sum_Q Q^2|E_Q|\ll B^2\int_0^1 |f(t)|^{-2/n}\,dt\le A_F B^2 .
\]
Indeed the substitution $x=ty$ has Jacobian $|y|$, so integrating
over both signs of $y$ gives $A_F=\int_{\R}|f(t)|^{-2/n}\,dt$.
This proves the first bound. For the second, use
$Z_F(h)=\sum_{1\le k\le B}P_F(h/k^n)$ and
$\sum_{k\le B}\log(2B/k)\ll B$.
\end{proof}

\section{The discrepancy and the least represented value}\label{lattice}
For a form without rational linear factors put
\[
 m(F)=\min_{\bv\in\Z^2\setminus\{0\}}|F(\bv)|,\qquad
 \tau=m(F)^{1/n}.
\]
The minimum is invariant under integral unimodular substitutions.
The following refinement of Theorem~\ref{main} will allow us to sum
the errors in the proof of Theorem~\ref{adelic}.

\begin{prop}\label{weighted}
Under the hypotheses of Theorem~\ref{main},
\begin{equation}\label{realweight}
 A_F\ll s\,\frac{\log(2\tau)}{\tau^2},\qquad
 |Z_F(h)-A_FB^2|\ll sB\,\frac{\log(2\tau)}{\tau}.
\end{equation}
\end{prop}

Throughout the proof we use the coordinates chosen in
Section~\ref{appr}, retaining the original value of $s$.
We divide the region in $0\le x\le y$ into bands $RB<y\le2RB$.
At a point of the region the slope $t=x/y$ satisfies
$|f(t)|\le R^{-n}$. We first estimate the lengths of the resulting
intervals of slopes. We then count, across all bands, the intervals
for which the corresponding lattice has a short vector.

\subsection{The width of an interval}

Let $I\subset[0,1]$ be an interval of length $\delta>0$ and
let $c$ be either endpoint. Suppose that
\begin{equation}\label{sub}
 |f(t)|\le R^{-n}\quad(t\in I),\qquad R>0.
\end{equation}
Interpolation at the $n+1$ equally spaced points of $I$ gives, for a polynomial $p$
of degree at most $n$ with $\sup_I |p|\le W$,
\begin{equation}\label{interp}
 |p(z)|\le W(2e)^n(1+|z-c|/\delta)^n\qquad(z\in\C).
\end{equation}
Indeed the sum of the reciprocals of the absolute Lagrange denominators on $[0,1]$
is $2^nn^n/n!$, and each numerator on the rescaled interval is
bounded by $(1+|z-c|/\delta)^n$. Applying \eqref{interp} to $f$ gives
\begin{equation}\label{interphom}
 |F(a,b)|^{1/n}\le \frac{2e}{R}\left(|b|+\frac{|a-bc|}{\delta}\right)
\end{equation}
for $a,b\in\C$, including $b=0$ by continuity. On nonzero integral
vectors the left side is at least $\tau$.

\begin{lem}\label{width}
In the chosen coordinates there are absolute constants $\eta>0$, $C_3$ such that
every interval satisfying \eqref{sub} with $R\ge1$ has
\begin{equation}\label{widthbd}
 \delta\le C_3 R^{-2-\eta}.
\end{equation}
\end{lem}
\begin{proof}
Bound the Mahler measure of $f(c+\delta z)$ by its maximum on
$|z|=1$. By \eqref{interp},
\begin{equation}\label{interpm}
 |a_n|\prod_i\max(\delta,|c-\alpha_i|)\le(4e/R)^n .
\end{equation}
In sparse coordinates take $c$ to be the right endpoint of $I$.
Divide $|a_n|\prod_i\max(c,|\alpha_i|)\ge |a_0|\ge1$ by the left
side of \eqref{interpm}. The first $s$ ratios are bounded by $2/\delta$
each, and the remaining product is at most $e^n$ by \eqref{angloss}.
Thus $\delta\le2(4e^2/R)^{n/s}$. For $R\ge4e^2$ this is $\ll R^{-8}$
since $n\ge8s$, and otherwise use $\delta\le1$.

For reduced coordinates we need two bounds. First put
$T=\log(2/\delta)$. Since $|c|\le1$ and $\delta\le1$,
\[
 \frac{\max(1,|\alpha_i|)}{\max(\delta,|c-\alpha_i|)}
 \le\exp\bigl(\min(T,u_i(c))\bigr).
\]
Multiply over $i$ and use \eqref{interpm}, \eqref{cluster} and $M\ge1$
to obtain
\begin{equation}\label{discwidth}
 n\log R\le T+C\sqrt{T(n\log M+n^2)}+O(n).
\end{equation}
The second bound uses the minimality of $M$ and holds even for $R<1$.
We claim that
\begin{equation}\label{minwidth}
 R^2\delta\ll M^{-1/n}.
\end{equation}
To see this, apply the map $(a,b)\mapsto (b/R,(a-bc)/(R\delta))$
to $\Z^2$. Its image lattice has covolume $1/(R^2\delta)$ and shortest length
$\gg1$ by \eqref{interphom}. A reduced basis in dimension two has product
of lengths at most $2/\sqrt3$ times the covolume. Indeed take a shortest vector,
complete it to a basis and subtract a multiple of the first vector
from the second until its parallel component is at most half the
first length. The angle between them then has sine at least
$\sqrt3/2$. Both lengths are therefore $O(1/(R^2\delta))$.
Pulling this basis back to $\Z^2$ gives a unimodular pair $\bv,\bw$.
By \eqref{interphom},
\[
 \max_{|z|=1}|F(z\bv+\bw)|^{1/n}\ll (R^2\delta)^{-1}.
\]
The left side is at least $M^{1/n}$ by minimality and Jensen's
formula, proving \eqref{minwidth}.

If $\log M\ge\eta n\log R$, \eqref{minwidth} suffices.
Otherwise, if $T\le(2+\eta)\log R$, division of \eqref{discwidth} by $n\log R$
for large $R$ gives
\[
 1\le (2+\eta)/3 + C\sqrt{(2+\eta)(\eta+1/\log R)}+O(1/\log R).
\]
Fix $\eta$ small enough and then take $R$ large to get a contradiction.
\end{proof}

\subsection{The cells}
Use the eight signed charts $0\le x\le y$, assigning each common
ray to exactly one chart. Omit the origin. Cut $[0,1]$ at the real
zeros of $ff'$ so that $|f|$ is monotone on each piece. There are
$O(s)$ pieces by Descartes' rule in sparse coordinates and by degree
in reduced coordinates. Again assign each shared endpoint to one
of its neighbors.

For $R=2^j$, $j\in\Z$, the condition $|f(t)|\le R^{-n}$ cuts
out an interval on each piece, possibly empty. When this interval
has positive length, write $I$ for its closure, $\delta$ for its
length and $c$ for the endpoint where $|f|$ is least. The corresponding
\emph{cell} is given, with the endpoint conventions just chosen, by
\begin{equation}\label{cell}
 RB<y\le 2RB,\qquad t=x/y\in I,\qquad |f(t)|\le (B/y)^n .
\end{equation}
An interval of length zero contributes nothing because $y>RB$.
The cells partition the region away from the origin. By hypothesis
none of their integral points is a zero of $F$.

In the coordinates
\[
 (x,y)\longmapsto\left(\frac y{RB},\frac{x-cy}{RB\delta}\right)
\]
a cell has boundary of bounded length consisting of a bounded number of arcs.
Indeed, if $u=|t-c|/\delta$ and $v=y/(RB)$, the cell is described by
\[
 0\le u\le1,\qquad 1<v\le\min(2,|f(t)|^{-1/n}/R).
\]
The upper bound is nonincreasing in $u$, so its graph has bounded
length. The map $(v,u)\mapsto(v,\pm vu)$ is Lipschitz on this box
(Figure~\ref{fig}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small]
\begin{scope}[x=2.25cm,y=2.4cm]
\draw[->] (-.05,0)--(2.36,0) node[right]{$v$};
\draw[->] (0,-.04)--(0,1.22) node[above]{$x/(RB)$};
\draw[thin,dashed,gray] (0,0)--(2.22,.5106)node[right,black]{$c$};
\draw[thin,dashed,gray] (0,0)--(1.24,1.1036)node[right,black]{$c+\delta$};
\draw[thin,dotted] (1,0)node[below]{$1$}--(1,.23) (2,0)node[below]{$2$}--(2,.46);
\fill[ink!13] (1,.23)--(2,.46)-- plot[domain=2:1,samples=41](\x,{.23*\x+.66/(\x*\x)})--cycle;
\draw[ink,thick] (1,.89)--(1,.23)--(2,.46)--(2,.625);
\draw[rust,very thick] plot[domain=1:2,samples=41](\x,{.23*\x+.66/(\x*\x)});
\end{scope}
\draw[->] (6,1.2)--(7.25,1.2);
\begin{scope}[xshift=8.05cm,x=2.25cm,y=2.4cm]
\draw[->] (-.05,0)--(2.36,0) node[right]{$v$};
\draw[->] (0,-.04)--(0,1.22) node[above]{$(x-cy)/(RB\delta)$};
\draw[thin,dotted] (0,1)node[left]{$1$}--(1,1);
\fill[ink!13] (1,0)--(2,0)-- plot[domain=2:1,samples=41](\x,{1/(\x*\x)})--cycle;
\draw[ink,thick] (1,1)--(1,0)node[below,black]{$1$}--(2,0)node[below,black]{$2$}--(2,.25);
\draw[rust,very thick] plot[domain=1:2,samples=41](\x,{1/(\x*\x)});
\node[rust] at (1.77,.74) {$v^{-2}$};
\end{scope}
\end{tikzpicture}
\caption{A cell before and after the linear change, with $v=y/(RB)$.
For the local model $R^3|f(t)|=(t-c)/\delta$ on an increasing piece,
the upper boundary becomes the graph of $v^{-2}$.}
\label{fig}
\end{figure}

For each pair $(R,I)$ put
\[
 W=\min_{(a,b)\in\Z^2\setminus\{0\}}
       \max\left(\frac{|b|}{R},\frac{|a-bc|}{R\delta}\right).
\]
We have $W\ge\tau/(4e)$ by \eqref{interphom} and $W\ge1/R$ by
integrality and $\delta\le1$. For a cell $\mathcal D$ in the original
variables write $N(\mathcal D)$ for its number of integral points.
We claim that
\begin{equation}\label{error}
 \vol(\mathcal D)\ll (B/W)^2,\qquad
 \bigl|N(\mathcal D)-\vol(\mathcal D)\bigr|\ll B/W .
\end{equation}

Indeed, the transformed lattice has shortest Euclidean length
$\lambda\asymp W/B$ and hence covolume $\gg\lambda^2$ by the reduced
basis argument above. Dividing the bounded area of the transformed
cell by this covolume gives the first bound. For the second, map the
reduced basis to the standard basis of $\Z^2$. The operator norm of
this map is $O(1/\lambda)$ since the sine of the angle between the
basis vectors is at least $\sqrt3/2$. Thus $O(1+1/\lambda)$ unit
disks cover the new boundary. Only unit squares centered at lattice
points and meeting the boundary can contribute to the discrepancy,
and each disk meets $O(1)$ such squares. This argument allows either
endpoint convention. It gives the claim when $W\le2B$. If $W>2B$,
the cell contains no integral point, since the transformed cell lies
in the box of sup norm at most two and excludes the origin. The first
bound now suffices.

The key is to count cells \emph{across all radii}. In each chart
we shall prove
\begin{equation}\label{layer}
 \#\{(R,I): W\le T\}\ll s\log(2T)\qquad(T\ge1).
\end{equation}
This will allow us to sum both bounds in \eqref{error}.

\subsection{Short vectors across scales}\label{shortvec}
Fix $T\ge1$ and let $K$ be a sufficiently large absolute constant.
Since $W\ge1/R$, only $R\ge1/T$ can contribute to \eqref{layer}.
The range $1/T\le R\le(2T)^K$ therefore accounts for
$O(s\log(2T))$ cells. It remains to consider
\[
 W\le T,\qquad R>(2T)^K.
\]
Choose a primitive minimizing vector $(a,b)$ with $b\ge0$, and put $r=|a-bc|$.
By \eqref{widthbd} and \eqref{interphom},
\begin{equation}\label{vineq}
 b\le RT,\qquad r\le TR\delta\ll T R^{-1-\eta},\qquad
 |F(a,b)|\le(4eT)^n.
\end{equation}
Thus $r<1/2$, so $b>0$. Proposition~\ref{uniformtail} at level
$(4eT)^n$ gives only $O(s)$ possible vectors with
$\max(|a|,b)>(8eT)^{C_1}$.

Put $U=(C_4 T)^{A}$ with $C_4,A$ sufficiently large absolute constants,
chosen before $K$. Distinguish $b\ge R/U$ from $b<R/U$.
In the first case a vector restricts the radius to $b/T\le R\le bU$.
We must still account for the possibility that many intervals at
the same radius give the same vector.

\subsection{Denominators comparable to the radius}
Suppose $R/U\le b\le RT$. By increasing $K$, we can assume
$b>(8eT)^{C_1}$ and $b$ exceeds any fixed power of $2U$ needed below.
Write $q=a/b$ in lowest terms. By \eqref{vineq}, every endpoint assigned
to $q$ belongs to
\[
 J_q=[q-D_b,q+D_b],\qquad D_b=C_3 T^{2+\eta} b^{-2-\eta}.
\]
We count incidences of these intervals with the $O(s)$ possible endpoints.
We may suppose $0<\eta\le1$.

Enclose each $J_q$ in a dyadic interval $J_q^+$ of length at most $16D_b$
from one of two nested grids, the ordinary dyadic grid and its translate by $1/3$.
Indeed, for a dyadic length in $(6D_b,12D_b]$ the two sets of boundaries
are separated by one third of this length, so $J_q$ cannot meet
both sets. Here $12D_b<1$ by the choice of $K$, and we use half-open
intervals.
Work separately in each grid. If $b\le b'$ and two such enclosures intersect
for distinct $q,q'$, then
\[
 (bb')^{-1}\le |q-q'|\le 32D_b,\qquad b'\ge b^{1+\eta/2}
\]
by our choice of $K$. In particular the enclosures are distinct and nested,
and
\begin{equation}\label{child}
 |J_{q'}^+|\le \frac{|q-q'|}{100 TU}.
\end{equation}
Indeed $16D_{b'}bb'\le16C_3 T^{2+\eta}(b')^{-\eta}\le(100TU)^{-1}$.
This also shows that $q$ cannot belong to $J_{q'}^+$, fixing the
direction of inclusion.

Order the enclosures by inclusion. There are $O(s)$ nodes by
Proposition~\ref{uniformtail}. Each endpoint $c$ is either $0$, $1$
or a real zero of $ff'$,
so there are only $O(s)$ possible values. For each such $c$, at most
one node contains $c$ outside all its children. At that node at most
two intervals have endpoint $c$ at each of $O(\log(2T))$ radii.

Now fix a child $J_{q'}^+$ of $J_q^+$ and a radius for $q$. If a cell for $q$ has endpoint $c$ in this child, then
\[
 \delta\ge \frac{b|q-c|}{TR}\ge \frac{|q-q'|}{2TU}.
\]
Thus by \eqref{child} the interval is longer than the child.
Two such intervals extending in the same direction must overlap
in their interiors, which is impossible at a fixed radius. Counting
at most two intervals per edge and radius gives $O(s\log(2T))$
cells in all.

\subsection{Smaller denominators and a cluster of roots}
Assume $b<R/U$. Put $q=a/b$, $d=|q-c|$, and $D_i=\max(\delta,|c-\alpha_i|)$.
By \eqref{interphom} and \eqref{vineq},
\begin{equation}\label{rbd}
 \frac{R}{4eb}\le d/\delta\le TR/b,\qquad d\le C_3 T/(bR^{1+\eta}).
\end{equation}
In particular $d>0$. By \eqref{interpm} and $|F(a,b)|\ge1$,
\[
 \left(\frac R{4eb}\right)^n\le\prod_i\frac{|q-\alpha_i|}{D_i}.
\]
Since $|q-\alpha_i|\le d+D_i$, each factor is bounded by
$(2d/\delta)\delta/\min(d,D_i)$. Using \eqref{rbd} we get
\begin{equation}\label{cost}
 \sum_i\log\frac{\min(d,D_i)}{\delta}\le n\log(8eT).
\end{equation}
Each root outside the disk $|c-z|<d/100$ contributes at least
$\log(R/(400eb))>\log(U/(400e))$ to this sum. Hence at least $(1-\eta/20)n$
roots satisfy
\begin{equation}\label{major}
 |c-\alpha_i|<d/100
\end{equation}
if $A,C_4$ were chosen large enough. This is impossible in sparse coordinates.
Indeed $0<r<1/2$ forces $c>0$ and $a\ge0$. For $a=0$ we have
$d=c$, and otherwise $bc\ge1-r>r$, so $d<c$.
Thus the roots in \eqref{major} have $|\arg\alpha_i|\le1/10$,
contradicting \eqref{angle}.

We are now in reduced coordinates, so $n<8s$. At least one root must fail
\eqref{major}. Otherwise complete $(a,b)$ to a unimodular basis with second
column $(z,w)$, adding a multiple of the first column so that $|z-cw|\le r/2$.
Then $|w|\le1/r+b/2$, and for every root
\[
 |a-b\alpha_i|\le1.01 r,\qquad
 |z-w\alpha_i|\le r/2+(1/r+b/2)d/100 .
\]
Both are less than $1/2$ for $K$ large, since $bd=r$.
The transformed Mahler measure would be at most $|a_n|2^{-n}<M$.
Consequently \eqref{cost} also gives
\begin{equation}\label{span}
 \log(R/b)\ll n\log(2T).
\end{equation}

\begin{lem}\label{few}
At most one fraction $q$ occurs among all the cells with $b<R/U$
under consideration in the chart.
\end{lem}
\begin{proof}
Put $m_0=M^{1/n}$. The two bounds we need are
\begin{equation}\label{dcontrol}
 m_0^{-2-\eta/2}\ll d\ll T/(b m_0).
\end{equation}
For the first, let $k$ be the number of roots in \eqref{major}.
The product formula for the discriminant gives
\[
 1\le\sqrt{|\disc F|}\le 2^{\binom n2}M^{n-1}d^{\binom k2}.
\]
Since $k\ge(1-\eta/20)n$ and $k-1\ge(1-3\eta/40)(n-1)$ for $n\ge3$,
$n(n-1)/\binom k2\le2+\eta/2$. For the second bound,
$\max(1,|\alpha_i|)\le 2D_i/\delta$, so \eqref{interpm} gives
$m_0\le8e/(R\delta)$. Apply \eqref{rbd}.

If two distinct fractions occur with $b\le b'$, their two sets of
roots in \eqref{major} intersect. Hence $|c-c'|\le(d+d')/100$, so
\[
 \frac1{bb'}\le2(d+d')\ll\frac{T}{b}\min(m_0^{-1},R_0^{-1-\eta}),
 \qquad R_0=(2T)^K .
\]
Thus $m_0\ll T b'$ and $b'\gg R_0^{1+\eta}/T$. But
\eqref{dcontrol}, \eqref{rbd} and $R'\ge b'/T$ imply
\[
 (T b')^{-2-\eta/2}\ll d'\ll T^{2+\eta}(b')^{-2-\eta},
\]
which bounds $b'$ by a fixed power of $2T$. This contradicts the choice
of $K$.
\end{proof}

\subsection{Counting cells for the exceptional fraction}
Among the cells with $b<R/U$, suppose the fraction $q$ of
Lemma~\ref{few} occurs. By \eqref{span} we can choose such a cell of
largest radius $R_*$. Write $c_*,d_*,\delta_*$ for its parameters.
The two disks in \eqref{major} for this and any other cell share
a root, so $|d-d_*|\le|c-c_*|\le(d+d_*)/100$ and $d_*/2\le d\le2d_*$.
For $\beta\in\C$ set
\[
 V(\beta)=\log\frac{\min(d_*,\max(\delta_*,|\beta-c_*|))}{\delta_*}.
\]
We claim
\begin{equation}\label{vcost}
 \sum_{\beta:\ f(\beta)f'(\beta)=0} V(\beta)\ll n\log(2T)
\end{equation}
with multiplicities. The assertion for $f$ is \eqref{cost}.
For $f'$ the mean value theorem on the segment from $c_*$ to $q$ gives
a point $\xi$ at which
\[
 |f'(\xi)|\ge \frac{b^{-n}-R_*^{-n}}{d_*}\ge\frac{b^{-n}}{2d_*}.
\]
By \eqref{interp} on the disk of radius $2\delta_*$ about $c_*$
and Cauchy's estimate, the Mahler measure of $f'(c_*+\delta_* z)$
is at most $(6e/R_*)^n/\delta_*$.
Divide $|f'(\xi)|$ by this Mahler measure, using $|\xi-c_*|\le d_*$, to obtain
\[
 \frac{\delta_*}{2d_*}\left(\frac{R_*}{6eb}\right)^n
 \le \prod_{f'(\beta)=0}\frac{|\xi-\beta|}
                    {\max(\delta_*,|\beta-c_*|)}
 \le (2d_*/\delta_*)^{n-1}
       \exp\left(-\sum_{f'(\beta)=0}V(\beta)\right).
\]
Now $d_*/\delta_*\le TR_*/b$, which proves the claim.

At any one radius $R$ the intervals in question have disjoint interiors and
lengths at least $b d_* /(2TR)$ by \eqref{rbd}. There are only $O(1)$
with $|c-c_*|< b d_* /(4TR)$, or $c\in\{0,1\}$.
Indeed, two intervals with endpoints in the indicated open interval
and extending in the same direction would overlap. Since
$bU<R\le R_*$, \eqref{span} bounds the number of radii by
$O(n\log(2T))$, giving the same bound for all these intervals.
For every other interval, $c$ is a zero of $ff'$ and, since $b<TR$,
\[
 e^{V(c)}\ge\frac{b d_*}{4TR\delta_*}\ge\frac{R_*}{16eTR}.
\]
So a given $c$ occurs at $O(V(c)+\log(2T))$ dyadic radii, at most twice at each.
By \eqref{vcost} the sum is $O(n\log(2T))$.
Since $n<8s$ here, Lemma~\ref{few} completes the proof of \eqref{layer}.

\subsection{Summation over the bands}
We finish the proof of Proposition~\ref{weighted}. Recall that
$W\ge\tau/(4e)$ and $\tau\ge1$. Grouping first $W\le\tau$ and then
$2^{j-1}\tau<W\le2^j\tau$ for $j\ge1$, we obtain from \eqref{layer},
for $\nu=1,2$,
\[
 \sum_{R,I} W^{-\nu}
 \ll \frac{s}{\tau^\nu}\sum_{j\ge0}2^{-j\nu}\log(2^{j+1}\tau)
 \ll s\,\frac{\log(2\tau)}{\tau^\nu}.
\]
With $\nu=2$ the first bound in \eqref{error} gives the area
estimate on taking $B=1$. With $\nu=1$ the second bound shows that
the cell discrepancies are absolutely summable and gives the
discrepancy estimate after summing over the charts. This proves
\eqref{realweight} and hence the upper bound in Theorem~\ref{main}.
\qed

\subsection{Multiple roots}
We record the extension needed in Section~\ref{places}.

\begin{cor}\label{multiple}
Suppose $F$ has no rational linear factor and the largest multiplicity
$r$ of a projective root is less than $n/2$. Then \eqref{realweight}
holds with constants depending only on $n$.
\end{cor}
\begin{proof}
Use reduced coordinates throughout, with constants depending on $n$.
We need the primitive bound in Proposition~\ref{uniformtail} and
the cell count \eqref{layer}.

For the primitive bound, first observe that Lemma~\ref{far} still
holds. If $F$ is a product of two coprime nonconstant forms, the
resultant estimate \eqref{resheight} suffices. Otherwise
$F$ is a scalar times the $r$th power of a primitive irreducible
form $G$ of degree $n/r>2$. Since $M(G)\le M$ and
$|G(x,y)|\le h^{1/r}$ at every solution, apply the irreducible
case to $G$. Next apply \eqref{cluster} to the product of the
distinct primitive irreducible factors of $F$, also of measure at
most $M$. Counting each root at most $r$ times gives
\[
 \sum_i\min(T,u_i(c))\le rT+O_n\big(\sqrt{T(1+\log M)}\big).
\]
In the proof of Proposition~\ref{uniformtail} the coefficient of
$\log y$ thus becomes $n-2r>0$ in place of $n-2$. The minimality
estimate \eqref{redpay} is unchanged, proving the primitive bound.

For \eqref{layer} we only need $\delta\ll R^{-2}$. This follows
from \eqref{minwidth}, whose proof did not use the discriminant.
For $R>(2T)^K$, the minimizing vector therefore satisfies
$|a-bc|\ll T/R<1/2$, so $b>0$. Choose $U=(C_4T)^A$ with
$\log(U/(400e))>n\log(8eT)$ and then take $K$ large enough in
terms of $n$. If $b\ge R/U$, the primitive bound leaves $O_n(1)$
vectors, each allowing $O_n(\log(2T))$ radii and $O_n(1)$ pieces
per radius. If $b<R/U$, the two bounds for $d/\delta$ in
\eqref{rbd} and hence \eqref{cost} still hold. The choice of $U$
forces every root to satisfy \eqref{major}, which is impossible
by the unimodular substitution preceding \eqref{span}. This proves
\eqref{layer}, and the summation above applies unchanged.
\end{proof}

\section{The height threshold}\label{counter}

We return to the original coordinates and the hypotheses of
Theorem~\ref{main}. Put
\[
 K=h/H^{1-s/n},\qquad \nu=n/s.
\]
In the chart $1\le x\le y$ we now use the slope $y/x$. Interpolation
bounds the length of an interval of small values in terms of $K$.
Comparing this length with the spacing of fractions explains the
threshold $\nu=2$.

\subsection{An interval of small values}
\begin{lem}\label{sparseint}
For $X>0$, every interval in $u\ge1$ on which
$|F(1,u)|\le h/X^n$ has length at most $32e K^{1/s}X^{-\nu}$.
\end{lem}
\begin{proof}
Write $F(1,u)=\sum_{i=0}^s b_i u^{m_i}$ with
$0=m_0<\cdots<m_s=n$. Let $L>0$ and $t$ be the length and midpoint
of the interval. Sample at $te^{j\delta}$, $0\le j\le s$, where
$\delta=L/(4st)$. These points lie in the closed right half of the
interval since $s\delta\le1/2$ and $e^{s\delta}\le1+2s\delta$.
Put $r_i=e^{m_i\delta}$. The samples are $\sum_i b_i t^{m_i}r_i^j$.
Taking their linear combination with the coefficients of
$\prod_{j\ne i}\frac{z-r_j}{r_i-r_j}$ isolates $b_i t^{m_i}$. Hence
\[
 |b_i|t^{m_i}
  \le\frac{h}{X^n}\prod_{j\ne i}\frac{1+r_j}{|r_i-r_j|}
  \le\frac{h}{X^n}\frac{(4/\delta)^s}{i!(s-i)!}
  \le\frac{h}{X^n}\left(\frac{32e t}{L}\right)^s.
\]
Indeed each ratio is at most
$2/(1-\exp(-|i-j|\delta))\le4/(|i-j|\delta)$, and
$i!(s-i)!\ge s!/2^s\ge(s/(2e))^s$.
As $t\ge1$ and $|b_s|\ge1$, the maximum of the left sides is at least
$\max(H,t^n)\ge H^{1-s/n}t^s$. Cancelling $t^s$ proves the lemma.
\end{proof}

\subsection{Growth of denominators}
For $n\ge2s$ define
\[
 \alpha=n/s-2,\qquad
 \G_\alpha(u)=
 \begin{cases}
  \log(1+\alpha u)/\log(1+\alpha)&\text{if }\alpha>0,\\
  u&\text{if }\alpha=0
 \end{cases}
 \qquad(u\ge0).
\]

\begin{prop}\label{transition}
Suppose $n\ge2s$ and $1\le h\le H^{1-s/n}$. Then
\begin{equation}\label{profile}
 P_F(h)\ll s\big(1+\G_\alpha(u)\big),\qquad
 u=\frac{\log H}{n(1+\Lambda/s)},\qquad
 \Lambda=\log(H^{1-s/n}/h).
\end{equation}
In particular \eqref{hrange} implies $P_F(h)\ll s(1+\rho^{-1})$.

For fixed $n\ge2s$ the order in \eqref{profile} is attained up to factors
depending on $n$. For every sufficiently large integer $a$ and
$0\le\lambda\le(\log a)/4$ there is a primitive irreducible form of the
prescribed degree and support size with $H\asymp_n a^n$ for which
$h=\lfloor e^{-\lambda} H^{1-s/n}\rfloor$ gives
$P_F(h)\gg_n 1+\G_\alpha(u)$.
\end{prop}

\begin{proof}[Proof of the upper bound]
Split $v\ge1$ at the zeros of $F(1,v)$ and its derivative.
By Descartes' rule there are $O(s)$ pieces on which $|F(1,v)|$
is monotone. Consider two distinct primitive solutions on one piece,
with fractions $y/x,y'/x'$ and $x\le x'$. Throughout the intervening
interval $|F(1,v)|\le h/x^n$. By Lemma~\ref{sparseint} and the lower
bound $1/(xx')$ for their distance,
\begin{equation}\label{jump}
 x'\ge(32e)^{-1}K^{-1/s}x^{\nu-1}.
\end{equation}
In a block $X\le x<2X$ the spacing is at least $1/(4X^2)$, giving
$O(1+K^{1/s}X^{2-\nu})$ fractions per piece.

For $K\le1$ each block with $X\ge1$ therefore contains $O(1)$
fractions. By Proposition~\ref{uniformtail} we can discard $O(s)$
points in all and assume $\log x\ll 1+(\log H)/n$.
On each piece order the remaining fractions by nondecreasing
denominator. Taking every $k$-th term for a sufficiently large
absolute $k$ partitions the list into $O(1)$ subsequences in which
successive denominators have ratio at least $e$. For consecutive
terms in such a subsequence, write $z=\log x$ and $z'=\log x'$.
By \eqref{jump},
\[
 z'-z\ge\max(1,\alpha z+\Lambda/s-\log(32e))
       \ge c(1+\Lambda/s+\alpha z)
\]
with an absolute $0<c<1$. After $j$ steps,
\[
 c(1+\Lambda/s)\sum_{i=0}^{j-1}(1+c\alpha)^i
 \le z_j\ll 1+(\log H)/n.
\]
If $\alpha=0$ this gives $j\ll 1+u$. Otherwise
$(1+c\alpha)^j\le1+C\alpha(1+u)$ for an absolute $C\ge1$.
Since $\log(1+c\alpha)\ge c\log(1+\alpha)$, we obtain
$j\ll \G_\alpha(C(1+u))\ll 1+\G_\alpha(u)$. The last inequality
uses concavity, monotonicity and the values $0,1$ at $0,1$.
Summing over the pieces and the signed coordinate charts gives
\eqref{profile}, since the axes contribute at most four primitive
points. Under \eqref{hrange}, $\Lambda\ge\rho\log H$ gives
$u\le s/(n\rho)$, and $\G_\alpha(u)\le\max(1,u)$.
\end{proof}

For $K>1$ and $n>2s$ the argument applies above the scale
$X_0=K^{1/(n-2s)}$. Indeed the block counts are bounded for $X\ge X_0$,
and $K^{-1/s}X_0^{\nu-2}=1$. Thus $z=\log(x/X_0)$ satisfies the same
recursion with $\Lambda=0$. Since $\log H<2\log h$,
Proposition~\ref{uniformtail} gives
\begin{equation}\label{comp}
 \#\{\bx\text{ counted by }P_F(h):\min(|x|,|y|)\ge X_0\}
 \ll s\big(1+\G_\alpha((\log h)/n)\big).
\end{equation}

Mueller and Schmidt \cite[p.~77]{Tri} suggested that the hypothesis
$n\ge9$ in their Theorems~2 and~3 could be relaxed to $n\ge5$.
We obtain the following estimates throughout this range.

\begin{cor}\label{trinomials}
For trinomials of degree $n\ge5$, let $P_F^*(h)$ count the primitive
solutions with $\min(|x|,|y|)\ge K^{1/(n-4)}$. Then
\[
 \begin{aligned}
 P_F(h)&\ll 1+\frac{\log(1+\log h/\log(2/K))}{\log n}
                      &&(K\le1),\\
 P_F^*(h)
 &\ll 1+\frac{\log(1+\log h)}{\log n} &&(K>1).
 \end{aligned}
\]
\end{cor}
\begin{proof}
Here $\log(1+\alpha)\asymp\log n$. For $K\le1$, substituting
$\log H=(\log h+\Lambda)/(1-2/n)$ in \eqref{profile} gives
$\alpha u\ll 1+\log h/\log(2/K)$. The other estimate follows
from \eqref{comp}.
\end{proof}

\subsection{Examples at and below the critical exponent}
\begin{proof}[Proof of the lower bound in Proposition~\ref{transition}]
Fix $n\ge2s$ and take $a,\lambda$ as in the proposition. We first
choose a sequence of convergents whose denominators grow at the rate
suggested by \eqref{jump}. We then construct a polynomial taking
small values near the last convergent.

Put $K_n=2^{2n+4}$. Construct a finite continued fraction
$\xi=[0;b_1,\ldots,b_l]$ starting with $v_0/u_0=0/1$.
Whenever the current convergent $v_j/u_j$ has $u_j\le a^{1/(2n)}$, take
\[
 b_{j+1}=\left\lceil K_n e^{\lambda/s} u_j^{\nu-2}\right\rceil.
\]
Stop at the first $u_l>a^{1/(2n)}$. For $0\le j<l$, the recurrence
$u_{j+1}=b_{j+1}u_j+u_{j-1}$, with $u_{-1}=0$, and the fact that
$\xi$ lies between consecutive convergents give
\[
 |\xi-v_j/u_j|\le\frac1{u_ju_{j+1}}
    \le K_n^{-1}e^{-\lambda/s}u_j^{-\nu},
 \qquad
 \log u_{j+1}\le(1+\alpha)\log u_j+C_n(1+\lambda).
\]
It follows that
\[
 \frac{\log a}{2n}<\log u_l
 \le C_n(1+\lambda)\sum_{i=0}^{l-1}(1+\alpha)^i.
\]
Evaluating this sum and using $l\ge1$ yields
$l\gg_n 1+\G_\alpha((\log a)/(1+\lambda))$, also when $\alpha=0$.

Put $\theta=a+\xi$ and subtract the Taylor polynomial of degree $s-1$
of $z^n$ at $\theta$ to obtain
\[
 g(z)=z^n-\sum_{i=0}^{s-1}\binom ni\theta^{n-i}(z-\theta)^i.
\]
By the alternating binomial identity the coefficient of $z^j$ for
$0\le j<s$ is
$(-1)^{s-j}\binom nj\binom{n-j-1}{s-j-1}\theta^{n-j}$.
Round the constant coefficient to a nearest member of $2+4\Z$
and the remaining coefficients below degree $s$ to nearest even
integers. Call the resulting polynomial $g_0$ and set
$F(X,Y)=X^n g_0(Y/X)$. The form is monic in $Y$ and $g_0$ is
Eisenstein at $2$. For large $a$ all the rounded coefficients are
nonzero, giving exactly $s+1$ terms, and $H\asymp_n a^n$ uniformly
in $\xi$.

For $0\le j<l$ take $x=u_j$ and $y=ax+v_j$. These positive pairs
are primitive and distinct. Since $\theta\le2a$ and $|\xi-v_j/u_j|\le1$,
the Taylor terms of order at least $s$ give
\[
 x^n |g(y/x)|\le 4^n x^n a^{n-s} |\xi-v_j/u_j|^s
      \le \tfrac1{16}e^{-\lambda}a^{n-s}.
\]
Rounding contributes at most $2s x^n(2a)^{s-1}\ll_n a^{s-1/2}$.
This is $o(e^{-\lambda}a^{n-s})$ uniformly, since $n\ge2s$ and
$\lambda\le(\log a)/4$. The constant coefficient gives $H\ge a^n/2$
for large $a$. Thus irreducibility and integrality give
$0<|F(x,y)|\le h=\lfloor e^{-\lambda}H^{1-s/n}\rfloor$ for all $l$
pairs. Finally $\Lambda=\lambda+o(1)$ and $\log H=n\log a+O_n(1)$,
so $u\asymp_n(\log a)/(1+\lambda)$. This proves the lower bound.
\end{proof}

For the upper bound in \eqref{endpt}, put $\Lambda=0$ in
\eqref{profile}. For the lower bound choose $\lambda=0$ and
$a=\lfloor c_n X^{1/n}\rfloor$ for a sufficiently small $c_n>0$.
Then $X\ll_n H\le X$, and rounding the level down does not change
the count. This proves both orders in \eqref{endpt}.

When $n=2s$ is fixed, the dependence on $\rho$ in
Theorem~\ref{primitive} is also sharp as $\rho\to0$. For
$0<\rho\le 1/(8n)$ take $\lambda=2n\rho\log a$. For sufficiently
large $a$ this gives $\lambda\ge\rho\log H$ and $P_F(h)\gg_n 1/\rho$.

\subsection{The obstruction from changing coordinates}
We prove the last assertion of Theorem~\ref{primitive}.
A unimodular change of variables can create a large coefficient
while preserving all primitive counts. The difficulty is to prescribe
the number of terms at the same time. We use a derivative to force
a block of coefficients to vanish, choosing the constants of integration
so that the form has small height in a second basis.

Assume $s<n<2s$. Write $r=n-s$ and $m=n-2r$, so $r,m\ge1$ and $m+r=s$.
Constants in this subsection may depend on $n$. Take $a$ a positive
multiple of $n!$ and put
\[
 d=\max(s-1,\lceil n/r\rceil),\qquad k=a^d.
\]
Define
\[
 \mathcal I_r g(X,V)=
 \frac1{(r-1)!}\int_0^V(V-u)^{r-1}g(X,u)\,du .
\]
This operator sends $V^j$ to $j!V^{j+r}/(j+r)!$.
Consider the degree-$n$ form
\begin{align}
 Q(X,V)={}&
 \frac{m!(kX)^r}{(m+r)!\,a^r}(X+aV)^{m+r} \label{Qdef}\\
 &+\mathcal I_r\!\left(\big((kX-V)^r-(kX)^r\big)(X+aV)^m\right).
 \notag
\end{align}
The first term is the $r$-fold antiderivative of $(kX)^r(X+aV)^m$
chosen to be divisible by $(X+aV)^{m+r}$. Hence $n!Q$ is integral and
\[
 \partial_V^r Q=(kX-V)^r(X+aV)^m.
\]

Set $F_0(X,Y)=Q(X,kX+Y)$. Then
\begin{equation}\label{forced}
 \partial_Y^r F_0=(-Y)^r((1+ak)X+aY)^m.
\end{equation}
The coefficients of $Y^i$ vanish for $r\le i<2r$ and are nonzero for
$2r\le i\le n$. They are positive for $0\le i<r$. Indeed $Q(1,V)$
is the sum of $\mathcal I_r((k-V)^r(1+aV)^m)$ and the Taylor
polynomial of order $r-1$ at $0$ of the first term in \eqref{Qdef}
with $X=1$. The Taylor polynomial has positive coefficients, and
the integral and its derivatives through order $r-1$ are positive
at $V=k$.

We claim that
\begin{equation}\label{heights}
 H(F_0)\asymp_n k^n a^m,\qquad H\big(Q(U-aV,V)\big)\ll_n k^r.
\end{equation}
For the lower bound on $F_0(1,0)$ restrict the integral at $V=k$
to $k/4\le u\le k/2$. The first term of \eqref{Qdef} after the
substitution $V=kX+Y$ has height $\ll_n(k/a)^r(ak)^{m+r}$.
A monomial of the integral arising from $V^j$ in $(kX-V)^r$ and
$V^\ell$ in $(X+aV)^m$ has height
$\ll_n k^{r-j}a^\ell k^{j+\ell+r}\le k^n a^m$ after this substitution.
For the second estimate in \eqref{heights}, put $X=U-aV$. The
first term now has height $\ll_n k^r$ since $X+aV=U$. For every
other term $j\ge1$. Expanding $(U-aV)^{m+r-j-\ell}$ gives the bound
\[
 \ll_n k^{r-j}a^\ell a^{m+r-j-\ell}
 \le k^{r-1}a^{s-1}\le k^r.
\]

Let $p$ be the least prime greater than $n$ and let $a$ tend to
infinity through multiples of $n!$ prime to $p$. Set
\[
 F(X,Y)=X^n+p\,n! F_0(X,Y).
\]
By \eqref{forced}, the coefficient of $Y^n$ is
$(-1)^r p(n-r)!a^m$. Thus $F(X,1)$ is Eisenstein at $p$.
Also $a\mid n!F_0(1,0)$, since the first term in $n!Q(1,k)$
contains $(k/a)^r$ and the integral terms contain a positive power
of $k$. As $d\ge3$ and $(n-r)!\mid a$, the coefficient of $X^n$
is coprime to that of $Y^n$. Hence $F$ is primitive. It has exactly
$n+1-r=s+1$ nonzero coefficients. The substitution
\begin{equation}\label{change}
 X=U-aV,\qquad Y=V-k(U-aV)
\end{equation}
has determinant one and transforms $F$ into
$(U-aV)^n+p\,n!Q(U-aV,V)$. This has height $\ll_n k^r$ by
\eqref{heights} and $a^n\le k^r$.

Take
\[
 \rho=\frac{mr}{2n(nd+m)},\qquad
 \gamma=(nd+m)(r/n-\rho)-dr=\frac{mr}{2n}>0.
\]
Since $H(F)\asymp_n a^{nd+m}$, the integer
$h=\lfloor H(F)^{r/n-\rho}\rfloor$ satisfies $h/k^r\gg_n a^\gamma$.
The transformed form takes values of absolute size $\ll_n k^r V^n$
on $1\le U\le V$. Thus for sufficiently small $c_n>0$ all coprime
pairs
\[
 1\le U\le V\le \lfloor c_n a^{\gamma/n}\rfloor
\]
give distinct primitive solutions by \eqref{change}. Irreducibility
excludes the value zero. In the square $1\le U,V\le L$, at most
$L^2\sum_{j\ge2}j^{-2}$ pairs have a common divisor greater than one.
The sum is strictly less than one, so symmetry gives
$\gg_n a^{2\gamma/n}\asymp_n H(F)^{2\rho/n}$ solutions in our
triangle. They have $X<0<Y$, and replacing $F(X,Y)$ by $F(-X,Y)$
makes the pairs positive. This completes the proof of
Theorem~\ref{primitive}.
\qed

\section{The Thue--Mahler inequality}\label{places}
We prove a more precise form of Theorem~\ref{adelic}. Write
\[
 \mS=\min_{\bx\in\Z^2\setminus\{0\}}|F(\bx)|_S,\qquad
 L_S(T)=\prod_{p\in S_0}\left(1+\frac{\log T}{\log p}\right)
 \quad(T\ge1).
\]
The minimum is a positive integer. Dividing a nonzero pair by its
greatest common divisor $k$ divides the value by $|k|_S^n\ge1$, so
some primitive pair attains the minimum.

\begin{prop}\label{minimum}
Under the hypotheses of Theorem~\ref{adelic}, put $m=\mS$.
Then
\begin{equation}\label{sweight}
 \sigma_{F,S}\ll_{n,t}\frac{\log(2m)L_S(m)}{m^{2/n}},
 \qquad
 |Z_{F,S}(h)-\sigma_{F,S}B^2|
 \ll_{n,t}B\,\frac{\log(2m)L_S(m)}{m^{1/n}}.
\end{equation}
Fix any set $S_0$ of $t$ primes congruent to $7$ modulo $8$.
For arbitrarily large $m$ there are primitive irreducible quartics
for which both estimates are sharp at $h=m$, up to factors depending
only on $t$.
\end{prop}

Since $L_S(m)\ll_t\log^t(2m)$, the two factors involving $m$ in
\eqref{sweight} are bounded uniformly in $m\ge1$. This gives
Theorem~\ref{adelic}. To prove the refinement we decompose each set of
prescribed valuations into a signed sum of lattices. Each lattice gives
an integral form $G$ to which we can apply \eqref{realweight}. The key
estimate, Proposition~\ref{active}, counts how many of these forms
can have $m(G)\le T$.

Let $r$ be the largest multiplicity of a projective root of $F$
over $\overline{\Q}$. Each irreducible factor has degree at least two,
so $r\le n/2$. Equality forces $F$ to be a scalar multiple of a power
of an irreducible quadratic. We treat this case separately below.
For $r<n/2$ all the local integrals are finite. Indeed, taking a unit
coordinate as denominator at $p$, or integrating along rays at infinity,
reduces local integrability at a root of multiplicity $b$ to that of
$|z|_v^{-2b/n}$ near zero.

\subsection{Primitive points of large norm}
Here $H$ denotes the height of $F$ in arbitrary integral coordinates.
\begin{lem}\label{big}
Suppose that $r<n/2$ and that $F$ has a unit coefficient at each
$p\in S_0$. Then for an effective $C_n$,
\begin{equation}\label{placefar}
 \#\{\bx\in\Z^2\text{ primitive}:0<|F(\bx)|_S\le h,\
             \|\bx\|_\infty>(2Hh)^{C_n}\}\ll_{n,t}1 .
\end{equation}
\end{lem}
\begin{proof}
Let $D_0$ be the product of the distinct primitive irreducible
factors of $F$, and put $d=\deg D_0$ and $\Delta=|\disc D_0|$.
Fix extensions to $\overline{\Q}$ of the places in $S$. At each
place normalize the $d$ distinct linear factors $L_i$ of $D_0$ to
have maximum coefficient norm one. The remaining scalar has modulus
$M(D_0)$ at infinity and norm one at every $p\in S_0$ by the Gauss
norm identity. The same description applies to $F$ with factors
$L_i$ of multiplicities $b_i\le r$ and with $M(F)$ in place of $M(D_0)$.

Fix a primitive solution $\bx$. At $p\in S_0$ choose $i$ minimizing
$|L_i(\bx)|_p$. Completing $\bx$ to a basis of $\Z_p^2$ gives
$|\det(L_i,L_j)|_p\le |L_j(\bx)|_p$ for $j\ne i$. All other determinants
have norm at most one. The discriminant formula gives
\[
 |\Delta|_p^{1/2}\le\prod_{j\ne i}|L_j(\bx)|_p,\qquad
 |L_i(\bx)|_p\le|\Delta|_p^{-1/2}|F(\bx)|_p^{1/r},
\]
since replacing every $b_j$ by $r$ can only decrease the product of the
norms.

At infinity put $Y=\|\bx\|_\infty$ and $\bw=\bx/Y$, and choose $i$
minimizing $|L_i(\bw)|$. A coordinate vector completes $\bw$ to a
basis of determinant $\pm1$, so $|\det(L_i,L_j)|\le2|L_j(\bw)|$.
The remaining determinants are at most $2$ in modulus. The product
of the determinants over all unordered pairs has modulus $\Delta^{1/2}M(D_0)^{1-d}$.
Since $|L_j(\bw)|\le2$, we have
\[
 \prod_j |L_j(\bw)|^r
 \le 2^{dr-n}\frac{|F(\bx)|}{M(F)Y^n},\qquad
 |L_i(\bw)|\ll_n M(D_0)^{d-1}\Delta^{-1/2}
 \left(\frac{|F(\bx)|}{M(F)Y^n}\right)^{1/r}.
\]
At each place complete the chosen form to a pair $l_{1v},l_{2v}$ by
a coordinate form so that the determinant has norm one. Write $N_v$
for the Euclidean norm at infinity and the maximum norm at a finite
place. Using $M(D_0)\le M(F)\le(n+1)H$ and
$\prod_{p\in S_0}|\Delta|_p^{-1/2}\le\Delta^{1/2}$ yields
\[
 \prod_{v\in S}\frac{|l_{1v}(\bx)l_{2v}(\bx)|_v}
 {N_v(\bx)^2\,|\det(l_{1v},l_{2v})|_v}
 \ll_n H^{d-1}h^{1/r}Y^{-n/r}.
\]

The quotient is unchanged by scaling either form. After one nonzero
coefficient is scaled to one, the other has degree at most $n$ and
absolute multiplicative height at most $(n+1)H$. Indeed, for a root
of a primitive irreducible factor its height raised to its degree
equals the Mahler measure of that factor, and inversion preserves
height. Thus the projective height of each form, using Euclidean
norms at infinity, is at most $\sqrt2(n+1)H$. There are at most
$(2n)^{t+1}$ choices of systems. Since $\bx$ is primitive, its
projective height is $N_\infty(\bx)$. As $n/r-2\ge1/r>1/n$,
for $Y>(2Hh)^{C_n}$ with $C_n$ sufficiently large the displayed
product is less than $N_\infty(\bx)^{-2-1/n}$ and
$N_\infty(\bx)>\sqrt2(n+1)H$. Evertse's quantitative Subspace
Theorem \cite[Theorem~(i), (1.3), p.~228]{Ev} over $\Q$, in dimension
two with $\delta=1/n$, now gives $O_{n,t}(1)$ rational lines.
Each contains just two primitive vectors.
\end{proof}

\subsection{Choice of an integral representative}

Put $\mathcal O=\Z[S_0^{-1}]$. We call the integral forms
$uF\circ A$ with $u\in\mathcal O^\times$, $A\in\GL_2(\mathcal O)$
the representatives of $F$. They have the same count, minimum and
volume. Indeed, $Z_{F,S}(h)$ counts twice the number of orbits of
nonzero solutions over $\mathcal O$ under scalar multiplication by
$\mathcal O^\times$. The minimum may likewise be taken over all
nonzero vectors in $\mathcal O^2$. Both assertions follow from
$|u|_S=1$ and the fact that each orbit contains a locally primitive
integral vector unique up to sign.

For the volume, integrate first at infinity to identify
$\sigma_{F,S}$ with the measure of
\[
 \left\{(\bx_v)\in\R^2\times\prod_{p\in S_0}U_p:
       0<\prod_{v\in S}|F(\bx_v)|_v\le1\right\}.
\]
The local zero sets have measure zero. To map the domain for
$uF\circ A$ onto this one, apply $A$ and then multiply every component
by the unique positive $S$-unit restoring all the finite components
to $U_p$. The inverse uses $A^{-1}$ followed by the same normalization.
On each of the countably many pieces where the unit is fixed, the
product of the local Jacobians is one by the product formula.

Fix $p\in S_0$ and suppose that $F$ has a unit coefficient at $p$.
Over $\overline{\Q}_p$ write $F$ as a product of $n$ linear forms
$L_i$, counted with multiplicity and normalized to have maximum
coefficient norm one, times a scalar of norm one. For $\bx\in U_p$
put $w_i=v_p(L_i(\bx))$, allowing infinity. The projective ball of
depth $j\ge0$ about $\bx$ is $U_p\cap\Gamma_j(\bx)$, where
\[
 \Gamma_j(\bx)=\Z_p\bx+p^j\Z_p^2
 =\{\bv\in\Z_p^2:v_p(\det(\bx,\bv))\ge j\}.
\]
This lattice has index $p^j$. In any basis of it the minimum valuation
of the coefficients of $F$ is
\begin{equation}\label{gaussplace}
 g_{\bx}(j)=\sum_i\min(j,w_i).
\end{equation}
Indeed, complete $\bx$ to a basis $\bx,\bv$ of $\Z_p^2$. If $w_i>0$
then $L_i(\bv)$ has norm one. In the basis $\bx,p^j\bv$ the minimum
coefficient valuation of $L_i$ is therefore $\min(j,w_i)$, also when
$w_i=0$. Now multiply the Gauss norms. A change of basis over $\Z_p$
preserves the ideal generated by the coefficients.

Call a representative \emph{balanced at $p$} if it has a unit coefficient
at $p$ and $g_{\bx}(1)\le n/2$ for all $\bx\in U_p$.
By concavity of \eqref{gaussplace} it then satisfies
\begin{equation}\label{lipschitz}
 0\le g_{\bx}(j)-g_{\bx}(i)\le (j-i)n/2\qquad(0\le i\le j).
\end{equation}

\begin{lem}\label{bal}
Let $\Hm$ be the least coefficient height among integral representatives
in this orbit. There is a representative balanced at every $p\in S_0$
with height $H\le(2\Hm)^{C_n}$.
\end{lem}
\begin{proof}
Start at height $\Hm$. At each $p\in S_0$ some coefficient is
a unit, since otherwise we could divide by $p$. If
$g_{\bx}(1)=e>n/2$, choose an integral matrix $A$ of determinant
$\pm p$ with entries bounded in modulus by $p$ whose columns span
$\Gamma_1(\bx)$ over $\Z_p$. For example, if the reduction of $\bx$
spans the line through $(1,a)$, $0\le a<p$, take columns $(1,a),(0,p)$,
interchanging coordinates if necessary. Replace $F$ by $p^{-e}F\circ A$.
This preserves primitivity at all primes in $S_0$ by the definition
of $e$ at $p$ and invertibility elsewhere. This is the binary
minimization step of \cite[Section~2, Algorithm~2.1]{ES}. When the
discriminant is nonzero its absolute value decreases by the factor
$p^{(n-1)(2e-n)}$.

To deal also with repeated roots, write $F=c\prod_{i=1}^n L_i$ over
$\overline{\Q}$. Let $\Pi$ consist of the permutations $\pi$ such
that $L_i,L_{\pi(i)}$ are nonproportional for every $i$, and put
$k=|\Pi|$. If we group identical directions consecutively, the cyclic
shift by $\lfloor n/2\rfloor$ belongs to $\Pi$ since $r\le n/2$.
In particular $k>0$. Put
\[
 I(F)=c^{2k}\prod_{\pi\in\Pi}\prod_{i=1}^n\det(L_i,L_{\pi(i)}).
\]
Each $L_i$ occurs $2k$ times, so the expression is independent of
the scalings. It is invariant under relabeling, hence rational by
Galois invariance. Normalizing the factors at each finite place gives
$|I(F)|_p\le1$ by the Gauss norm identity, so $I(F)$ is a nonzero
integer. At infinity $|I(F)|\le(2^n M(F)^2)^k$.

The step above leaves $\Pi$ unchanged and multiplies $|I|$ by
$p^{k(n-2e)}\le p^{-k}$. Thus the process terminates, and the product
of the primes used, with repetition, is bounded by the $k$th root
of the initial $|I|$, hence is $\ll_n\Hm^2$. Each step increases
height by at most a factor $C_n p^n\le p^{C'_n}$. The height bound
follows on multiplying these estimates.
\end{proof}

Until we return to powers of quadratics, assume $r<n/2$ and fix a
balanced representative as in Lemma~\ref{bal}. We use its height $H$ for upper bounds and the
minimum height $\Hm$ for lower bounds.

\subsection{Valuation conditions as signed sums of lattices}\label{localdecomp}

For the one-variable decomposition of polynomial congruences see
Bombieri and Schmidt \cite[Lemma~7]{BS} and Stewart
\cite[Theorem~2, p.~798]{St91}. We need a projective version that
allows repeated roots and records the depth of each ball.

For each integer $e\ge0$ the set of $\bx\in U_p$ with
$v_p(F(\bx))\ge e$ is a disjoint union of at most $n$ projective balls.
For each such point take the least $j$ with $g_{\bx}(j)\ge e$.
This depth exists since \eqref{gaussplace} eventually equals
$v_p(F(\bx))$ or tends to infinity. The entire ball satisfies the
valuation condition. Two intersecting balls are nested, since
$\bx'\in U_p\cap\Gamma_j(\bx)$ implies $\Gamma_j(\bx')=\Gamma_j(\bx)$.
By \eqref{gaussplace}, the depth of the larger ball already suffices
at the center of the smaller one, so minimality forces equality.

Label each point by an index $i$ maximizing $w_i$, breaking ties
arbitrarily. If two points have the same label, complete $L_i$ by
a coordinate form to a matrix of determinant of norm one. Expanding
the determinant of the transformed points gives
\[
 v_p(\det(\bx,\bx'))\ge\min(w_i,w_i'),
 \qquad w_i'=v_p(L_i(\bx')).
\]
For $j>0$ we have $w_i>j-1$, since otherwise $g_{\bx}(j-1)=v_p(F(\bx))$.
The same holds for $\bx'$ at depth $j'>0$. As the determinant has
integral valuation when nonzero, it follows that
\[
 v_p(\det(\bx,\bx'))\ge\min(j,j').
\]
This is automatic if either depth is zero. Thus the balls intersect,
and each label occurs on at most one of the disjoint balls. The
determinant bound holds even if the two valuation thresholds differ.
For the exact value $e=v_p(F(\bx))<\infty$, \eqref{gaussplace} gives
the least depth $j=\lceil\max_i w_i\rceil\le e$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=.92cm,font=\small,
 b/.style={draw=ink!80,rounded corners=2pt,inner sep=4pt,minimum width=1.46cm},
 a/.style={b,fill=ink!10},
 leaf/.style={b,draw=rust,fill=rust!8}]
\node[anchor=east] at (-1.35,0) {$z\bmod 3$};
\node[anchor=east] at (-1.35,-1.16) {$z\bmod 9$};
\node[anchor=east] at (-1.35,-2.32) {$z\bmod 27$};
\node[a] (p) at (4,0) {$1\mid 2$};
\node[a] (q) at (1.8,-1.16) {$1\mid 4$};
\node[b] (r) at (5,-1.16) {$4\mid 2$};
\node[b] (s) at (7.5,-1.16) {$7\mid 2$};
\node[b] (u) at (-.5,-2.32) {$1\mid 4$};
\node[leaf] (v) at (1.8,-2.32) {$10\mid 5$};
\node[leaf] (w) at (4.1,-2.32) {$19\mid 5$};
\foreach \j in {q,r,s}{\draw[ink] (p)--(\j);}
\foreach \j in {u,v,w}{\draw[ink] (q)--(\j);}
\end{tikzpicture}
\caption{The branch $z\equiv1\bmod3$ for
$F(z,1)=(z^2-10)(z^2-19)$. A box $a\mid b$ records the residue $a$
and the coefficient valuation $g_{(a,1)}(j)=b$ at depth $j$.
Only the two marked descendants reach level $5$.
In fact $z=1+9u$ gives $z^2\equiv1+18u\bmod27$.}
\label{tree}
\end{figure}

Figure~\ref{tree} illustrates how the balls separate as $e$ increases.
Fix a tuple of exact valuations $\mathbf e=(e_p)_{p\in S_0}$ and put
$D=\prod_{p\in S_0} p^{e_p}$. To obtain its indicator, including local
primitivity, subtract the indicator for level $e_p+1$ from that for
level $e_p$ at each prime. Replace each ball indicator by the
indicator of its lattice minus that of the intersection with
$p\Z_p^2$. Multiplying gives a signed sum of at most $(4n)^t$ terms.

By the Chinese remainder theorem each term defines an integral lattice
$A\Z^2$ with the indicated completions at $p\in S_0$, full completions
elsewhere, and index $|\det A|$ supported on $S_0$. Fix a basis $A$
for each term. The form
\[
 G=D^{-1}F\circ A
\]
is integral by \eqref{gaussplace}, since the coefficients remain
divisible by $p^{e_p}$ on every sublattice. The real condition for
this tuple is $0<|F|\le Dh$. Hence its contribution to $Z_{F,S}(h)$
is the signed sum of the $Z_G(h)$. The finite local weight on this
tuple is $D^{2/n}$, and the product of the local measures of a
lattice term is $|\det A|^{-1}$. Thus the contribution to $\sigma_{F,S}$
is the corresponding signed sum of
\[
 A_G=\frac{D^{2/n}}{|\det A|}A_F .
\]
These identities are finite for each tuple. We justify the summation
over all tuples below.

\subsection{A determinant estimate when the minimum height is large}
\begin{lem}\label{largeorbit}
For a sufficiently large effective $C=C(n,t)$, if $\Hm>(2h)^C$ then
there are $O_{n,t}(1)$ globally primitive $\bx$ with $0<|F(\bx)|_S\le h$.
\end{lem}
\begin{proof}
By Lemmas~\ref{bal} and~\ref{big} we may discard $O_{n,t}(1)$ points
and suppose that $\|\bx\|_\infty\le\Hm^{O_n(1)}$. Omit the at most
four primitive points on the axes. Signed permutations preserve both
heights and the balancing conditions, so it suffices to work in the
chart $\bx=(x,y)$, $1\le x\le y$. Put $z=x/y$ and write
$\alpha_i$ for the roots of $F(X,1)$ with multiplicity.

For $e_p=v_p(F(\bx))$ take the least depths $j_p$ as above, and put
$J=\prod_p p^{j_p}$, $D=\prod_p p^{e_p}$, with products over $S_0$.
Then $J\mid D$. The joint lattice of these balls is
$\Z\bx+J\Z^2$. Indeed, complete $\bx$ to a unimodular basis and
multiply its second vector by $J$. After adding a multiple of $\bx$
to that vector we obtain a basis $\bx,(u,w)$ with
$xw-yu=J$ and $|w|\le y$. Substitution in this basis and division
by $D$ gives an integral form $G$ by \eqref{gaussplace}. It is a
representative since $J,D$ are $S$-units.
By minimality of $\Hm$, \eqref{mah} and
$u-w\alpha_i=w(z-\alpha_i)-J/y$, we have
\[
 \begin{aligned}
 2^{-n}\Hm\le M(G)
 &=\frac{|F(\bx)|}{D}
 \prod_i\max\left(1,\frac{|u-w\alpha_i|}{|x-y\alpha_i|}\right)\\
 &\le 2^n h\prod_i\max\left(1,\frac{J}{y^2|z-\alpha_i|}\right).
 \end{aligned}
\]
For $C$ sufficiently large, $\Hm/(4^nh)\ge\Hm^{1/2}>1$.
Thus some root, possibly complex, satisfies
\begin{equation}\label{placegap}
 |z-\alpha_i|\le \Hm^{-1/(2n)}J/y^2.
\end{equation}

Label each point by this $i$ and by a maximizing factor at each
finite place. For a fixed label partition the range of each of the
$t+1$ numbers
\[
 \log y,\qquad j_p\log p\quad (p\in S_0)
\]
into intervals of length $\varepsilon\log \Hm$, where
$\varepsilon=1/(8n(t+1))$. Only $O_{n,t}(1)$ boxes occur, since
$J\le D\le|F(\bx)|\le(n+1)Hy^n$ and $H,y\le\Hm^{O_n(1)}$.
Two distinct primitive points in this chart give distinct fractions.
For two in the same box with the same label, the determinant
divisibility in Section~\ref{localdecomp} gives
\[
 |\det(\bx,\bx')|\ge J_0=\prod_p p^{\min(j_p,j'_p)} .
\]
Yet $J/J_0,J'/J_0\le\Hm^{t\varepsilon}$ and
$y'/y,y/y'\le\Hm^\varepsilon$. By \eqref{placegap},
\[
 |\det(\bx,\bx')|\le \Hm^{-1/(2n)}(J y'/y+J' y/y')
 \le 2J_0\Hm^{-1/(2n)+(t+1)\varepsilon}<J_0,
\]
a contradiction. There are at most $n^{t+1}$ labels, proving the lemma.
\end{proof}

\subsection{Counting the forms with small minimum}
Keep a separate copy of $G$ for each signed term of each valuation tuple,
even when two such forms coincide.

\begin{prop}\label{active}
For $T\ge1$ the number of these copies with $m(G)\le T$ is
$O_{n,t}(L_S(T))$.
\end{prop}
\begin{proof}
Fix a copy $G=D^{-1}F\circ A$ from the tuple $\mathbf e$.
For each $p\in S_0$ the lattice $A\Z_p^2$ is contained in some
$\Gamma_j(\mathbf z)$ with $g_{\mathbf z}(j)\ge e_p$. This holds
also for a term formed by intersection with $p\Z_p^2$.

Choose a primitive $\bv$ attaining $m(G)$ and write $A\bv=k\bx$
with $k>0$ and $\bx$ primitive. Since $A$ is invertible away from
$S_0$, $k$ is supported on $S_0$. Write $e'_p=v_p(F(\bx))$ and
$a=v_p(k)$. Taking the determinant with $\mathbf z$ shows that
$\bx\in\Gamma_{\max(j-a,0)}(\mathbf z)$. Thus \eqref{lipschitz} gives
\[
 e'_p\ge g_{\mathbf z}(\max(j-a,0))\ge e_p-na/2.
\]
Consequently
\begin{equation}\label{transfer}
 v_p(G(\bv))=na+e'_p-e_p\ \ge\ |e_p-e'_p|.
\end{equation}
Indeed, the left side dominates $e'_p-e_p$ since $a\ge0$, and
$e_p-e'_p$ since $2(e_p-e'_p)\le na$. This two-sided control of the
change in valuation is the reason for balancing the form.

Suppose $m(G)\le T$. As $k,D$ are $S$-units, \eqref{transfer} gives
\begin{equation}\label{near}
 |F(\bx)|_S=|G(\bv)|_S\le T,\qquad
 \sum_{p\in S_0}|e_p-e'_p|\log p\le\log T.
\end{equation}
If $\Hm>(2T)^C$, Lemma~\ref{largeorbit} gives only $O_{n,t}(1)$
choices for $\bx$. For fixed $\bx$ there are at most
$1+2\log T/\log p$ choices of $e_p$, hence $O_t(L_S(T))$ tuples.

Otherwise $H\le(2T)^{O_{n,t}(1)}$ by Lemma~\ref{bal}. By
Lemma~\ref{big} all but $O_{n,t}(1)$ possible $\bx$ have norm at
most $(2T)^{O_{n,t}(1)}$. For these points \eqref{near} gives
\[
 D\le T\prod_{p\in S_0}p^{e'_p}\le T|F(\bx)|\le(2T)^{O_{n,t}(1)} .
\]
Thus each $e_p$ has $O_{n,t}(1+\log T/\log p)$ possibilities,
bounding the number of tuples for all these points together by
$O_{n,t}(L_S(T))$. Handle each exceptional $\bx$ separately as before.
There are at most $(4n)^t$ terms per tuple.
\end{proof}

\subsection{Absolute convergence}
For every nonzero $\bv\in\Z^2$ and every signed term we have
\[
 |G(\bv)|\ge |G(\bv)|_S=|F(A\bv)|_S\ge m.
\]
Therefore $m(G)\ge m$. For $\beta>0$, group the copies by
$2^jm\le m(G)<2^{j+1}m$. Proposition~\ref{active} gives
\begin{align*}
 \sum_G m(G)^{-\beta}\log(2m(G))
 &\ll_{n,t} m^{-\beta}
 \sum_{j\ge0} 2^{-j\beta}L_S(2^{j+1}m)\big(\log(2m)+j\big)\\
 &\ll_{n,t,\beta}m^{-\beta}\log(2m)L_S(m),
\end{align*}
since $L_S(2^{j+1}m)\le(j+2)^t L_S(m)$. Each $G$ has the same
root multiplicities as $F$ and no rational linear factor.
Applying Corollary~\ref{multiple} with $\tau=m(G)^{1/n}$, then the
last bound with $\beta=2/n$ and $1/n$, respectively, gives
\[
 \sum_G A_G\ll_{n,t}\frac{\log(2m)L_S(m)}{m^{2/n}},\qquad
 \sum_G |Z_G(h)-A_GB^2|
 \ll_{n,t} B\frac{\log(2m)L_S(m)}{m^{1/n}}.
\]
In particular $\sum_G Z_G(h)$ also converges. We may now sum the
signed identities of Section~\ref{localdecomp} over all tuples.
This proves \eqref{sweight} for $r<n/2$.

\subsection{Powers of a quadratic}
Suppose $n=2r$ and $F=cQ^r$ for a primitive irreducible integral
quadratic $Q$ and a nonzero integer $c$. Finiteness of the volume
is equivalent to $Q$ having no zero direction at any place in $S$,
since a simple local root of $Q$ produces a logarithmic divergence.
Remove the $S_0$-part of $c$ and balance $Q$ by the discriminant
step of Lemma~\ref{bal}, which works in degree two. These changes
replace $F$ by a representative.

We claim that $v_p(Q(\bx))\le1$ for $\bx\in U_p$. Otherwise complete
$\bx$ to a basis $\bx,\bv$ of $\Z_p^2$ and write
$Q(\bx+T\bv)=a+bT+c' T^2$. Then $p^2\mid a$. Since balancing $Q$
gives $\min(v_p(a),1+v_p(b),2+v_p(c'))\le1$, the coefficient $b$
is a unit. Hensel's lemma lifts the root $T=0\bmod p$ to a local
zero, a contradiction.

It follows that $e_p\in\{0,r\}$, so there are at most $2^t$ nonempty
tuples. The signed decomposition of Section~\ref{localdecomp} applies
without any restriction on multiplicities. As $Q$ is definite, each
region $|G|\le1$ is an ellipse. A linear map taking it onto the unit
disk takes $\Z^2$ to a lattice of shortest length
$\lambda=m(G)^{1/n}$ by homogeneity. A reduced basis gives covolume
$\gg\lambda^2$, hence $A_G\ll\lambda^{-2}$. The boundary estimate
preceding \eqref{error} gives a discrepancy $O(1+B/\lambda)$,
including the omission of the origin. For $B<\lambda$ the count is
zero and $A_G B^2\ll (B/\lambda)^2$. Thus the discrepancy is always
$O(B/\lambda)$. Since $m(G)\ge m$ as before, summation over the
$O_{n,t}(1)$ terms proves \eqref{sweight} in the remaining case.
All the constants are effective. This completes the proof of
Theorem~\ref{adelic}.
\qed

\subsection{Sharpness of the dependence on the minimum}
Take any set $S_0$ of $t$ primes $p\equiv7\bmod8$. For a real
parameter $D\to\infty$ put
\[
 N=7^{\lceil D/\log7\rceil}\prod_{p\in S_0}p^{\lfloor D/\log p\rfloor},
 \qquad a=N^2+1,\qquad
 q=X^2-2Y^2,\quad u=X^2+2Y^2.
\]
Thus $\log N\asymp_t D$. Consider the quartic
\[
 F=a^2q^2+N^2u^2 .
\]
Its coefficients at $X^4,X^2Y^2,Y^4$ are $a^2+N^2$,
$4(N^2-a^2)$ and $4(a^2+N^2)$. Since $(a,N)=1$ and $a^2+N^2$
is odd, the form is primitive. A root $z$ of $F(z,1)$ satisfies,
up to conjugation,
\[
 z^2=2\,\frac{a-iN}{a+iN}
     =\frac{2(a-iN)^2}{a^2+N^2}.
\]
This number generates $\Q(i)$ and is not a square in it. Indeed,
$2/(a^2+N^2)$ has odd $2$-adic valuation, whereas a positive rational
number that is a square in $\Q(i)$ must be a square in $\Q$.
It follows that $[\Q(z):\Q]=4$, proving irreducibility.

For $p\in S_0$, $2$ is a square and $-1$ is a nonsquare modulo $p$.
Thus $u$ is a unit on $U_p$, and two squares of equal valuation
cannot cancel modulo the next power of $p$. Writing $\ell_p=v_p(N)$
we obtain
\[
 v_p(F(\bx))=2\min\{v_p(q(\bx)),\ell_p\}\qquad(\bx\in U_p).
\]
For $\ell_p=0$ this follows from the unit $Nu(\bx)$, and otherwise
$a$ is a unit. Hence the part removed from $F(\bx)$ divides
$q(\bx)^2$ for every nonzero locally primitive integral pair.
Since $q$ has no rational zero direction, this gives
\[
 |F(\bx)|_S\ge a^2+N^2\left(\frac{u(\bx)}{q(\bx)}\right)^2
 \ge a^2+N^2 .
\]
Equality requires $xy=0$. On each axis the nonzero coordinate is
coprime to all the primes in $S_0$. As $F(0,1)=4F(1,0)$ and
$2\notin S_0$, only $\pm(1,0)$ attain the bound among locally
primitive pairs. Thus $m=a^2+N^2$ and $Z_{F,S}(m)=2$.

Using $z=X/Y$ in the real area integral gives
$A_F=\int_{\R} F(z,1)^{-1/2}\,dz$. Restrict to
$N/a\le z-\sqrt2\le1$. There $F(z,1)\ll a^2(z-\sqrt2)^2$, so
$A_F\gg a^{-1}\log N$. At $p\in S_0$ the set in $U_p$ with
$v_p(q)=j$ has measure $2(1-1/p)^2p^{-j}$ for $j\ge1$. Indeed, $Y$
must be a unit and the two simple roots of $z^2-2$ give two residue
classes modulo $p^j$, each with one lift modulo $p^{j+1}$ on which
the valuation exceeds $j$. The integrand is $p^j$ for
$1\le j\le\ell_p$ and is at least one throughout $U_p$. Hence
\[
 \int_{U_p}|F|_p^{-1/2}\,d\bx
 \gg 1+\ell_p\gg_t 1+\frac{\log m}{\log p},
\]
where we used $\ell_p\ge\lfloor D/\log p\rfloor$ and
$\log m\asymp_t D$. Multiplying the local bounds gives
$\sigma_{F,S}\gg_t m^{-1/2}\log(2m)L_S(m)$. At $h=m$ the main
term is therefore $\gg_t\log(2m)L_S(m)$, whereas the count is two.
The discrepancy has the claimed order as $D\to\infty$, proving
Proposition~\ref{minimum}.
\qed

\subsection{The discriminant away from the prescribed primes}\label{outdisc}
When the roots are simple, the volume also admits a bound independent
of the degree. It involves only the part of the discriminant supported
outside $S_0$.

\begin{prop}\label{adelicdisc}
Suppose $\disc F\ne0$ and put $D_S=|\disc F|_S$. Then
\[
 D_S^{1/(n(n-1))}\sigma_{F,S}
 \le 3\mathrm B(1/3,1/3)\prod_{p\in S_0}18(1-p^{-1}).
\]
\end{prop}

\begin{proof}
Fix $p\in S_0$ and normalize Haar measure by $\operatorname{vol}(\Z_p)=1$.
Write $f(z)=F(z,1)=a_n\prod_i(z-\alpha_i)$ over $\overline{\Q}_p$.
The change of variables $x=zy$ gives
\[
 \int_{U_p}|F(x,y)|_p^{-2/n}\,dx\,dy
   =(1-p^{-1})\int_{\Q_p}|f(z)|_p^{-2/n}\,dz.
\]
Indeed the line $y=0$ is null. For fixed $z$ the condition on $y$ is
$|y|_p=\max(1,|z|_p)^{-1}$. The measure of this shell is
$(1-p^{-1})|y|_p$, and the remaining power of $|y|_p$ after the
Jacobian is $-1$.

For a three-element subset $I$ of $\{1,\ldots,n\}$ put
\[
 K_I(z)=
 \frac{\displaystyle\prod_{i<j,\ i,j\in I}|\alpha_i-\alpha_j|_p^{1/3}}
      {\displaystyle\prod_{i\in I}|z-\alpha_i|_p^{2/3}}.
\]
The geometric mean of the $K_I(z)$ is
$|\disc F|_p^{1/(n(n-1))}|f(z)|_p^{-2/n}$.
Indeed a given pair occurs in a proportion $6/(n(n-1))$ of the
triples and a given index in a proportion $3/n$. The powers of
$|a_n|_p$ cancel. By the arithmetic--geometric mean inequality it
suffices to bound each $\int_{\Q_p}K_I(z)\,dz$ by $18$.

Order the three distances to $z$ as $u\le v\le w$, with
$u=|z-\alpha_i|_p$, and let $d_i$ be the distance from $\alpha_i$
to the nearer of the other two roots in $I$. The ultrametric
inequality gives $d_i\le v$, and the two remaining pairwise
distances are at most $w$. Consequently
\[
 K_I(z)\le\frac{d_i^{1/3}}{u^{2/3}v^{2/3}}
 \le g_{d_i}(u),\qquad
 g_d(r)=\min\{d^{-1/3}r^{-2/3},d^{1/3}r^{-4/3}\}.
\]
For $\alpha\in\overline{\Q}_p$, the set of $z\in\Q_p$ with
$|z-\alpha|_p\le R$ has measure at most $R$. If nonempty it is a
ball about any of its points. Since $g_d$ decreases, integration
over its superlevel sets gives
\[
 \int_{\Q_p}g_d(|z-\alpha|_p)\,dz\le\int_0^\infty g_d(r)\,dr=6,
\]
the two intervals separated by $d$ contributing $3$ each.
Summing over the three choices of $i$ proves the local estimate.
Multiplication over $S_0$ and Bean's inequality at infinity give
the result.
\end{proof}

\appendix
\section{The contribution of a rational zero}\label{ratapp}
Let $F$ be a fixed integral binary form of degree $n\ge3$ with
nonzero discriminant. We now allow rational linear factors, still
excluding the points where $F=0$. Stewart \cite[Corollary~4]{St}
gives an $O_F(h^{1/(n-1)})$ error with explicit height dependence.
This estimate enters the study of distinct represented integers
\cite{SX}. We identify the term of this order in the pair count.

\begin{prop}\label{ratthm}
Choose one primitive vector $\bv=(a,b)$ on each rational zero line
and put $L_{\bv}=bX-aY$, $\gamma_{\bv}=(F/L_{\bv})(a,b)$ and
$\sigma=1/(n-1)$. Then
\begin{equation}\label{ratsecondary}
 Z_F(h)=A_FB^2+
 4\zeta(\sigma)\Big(\sum_{\bv}|\gamma_{\bv}|^{-\sigma}\Big)
 h^\sigma+O_F(B).
\end{equation}
\end{prop}
Since $\zeta(\sigma)<0$, even one rational zero direction precludes
the error in Theorem~\ref{main} for a fixed form.

\begin{proof}
If the sum is empty, apply Theorem~\ref{main}. Otherwise fix
one of the chosen vectors $\bv$. The quotient $F/L_{\bv}$ is
integral by primitivity of $L_{\bv}$, and $\gamma_{\bv}\ne0$ since
the factor is simple. Choose $\bw\in\Z^2$ with $L_{\bv}(\bw)=1$.
In the unimodular coordinates
\[
 \bx=u\bv+v\bw,\qquad F(\bx)=vG(u,v),\qquad
 G(1,0)=\gamma_{\bv},
\]
take the sector $|u|\ge C|v|$, omitting the origin.
Choose $C$ large enough that the sectors for the different lines are
disjoint and $|G(r,1)|$ increases strictly outwards on each tail
$|r|\ge C$, with no zero or critical point there.

For fixed $v>0$ the section in $u$ of the region $|F|\le h$ in this
sector has length $B\Lambda(v/B)$, where
\[
 \Lambda(t)=t\,\operatorname{meas}
 \{r:|r|\ge C,\ |G(r,1)|\le t^{-n}\}.
\]
This vanishes for $t>T$ with $T$ fixed. To analyze the singularity
at zero, put $r=t^{-1-\sigma}z$. The two outer endpoints in $z$
solve $|G(z,t^{1+\sigma})|=1$. At $t=0$ the roots
$\pm|\gamma_{\bv}|^{-\sigma}$ are simple, so these endpoints are
analytic in $t^{1+\sigma}$ near zero. Thus
\[
 \Lambda(t)=2|\gamma_{\bv}|^{-\sigma}t^{-\sigma}+E(t)
 \qquad(0<t\le T),
\]
where $E(t)=O_F(t)$ with bounded derivative near zero.
Away from zero $\Lambda(t)/t$ is monotone, so $E$ has bounded
variation on $(0,T]$.

For each positive integral $v\le BT$ rounding the endpoints of at
most two intervals costs $O(1)$. The contribution of $E$ differs
from its area by $O_F(B)$ by bounded variation. For the singular
term, Euler summation gives
\[
 \sum_{1\le j\le BT} j^{-\sigma}
 =\frac{(BT)^{1-\sigma}}{1-\sigma}+\zeta(\sigma)+O_F(B^{-\sigma}).
\]
Consequently
\[
 B\sum_{1\le j\le BT}\Lambda(j/B)-B^2\int_0^T\Lambda(t)\,dt
 =2|\gamma_{\bv}|^{-\sigma}\zeta(\sigma) B^{1+\sigma}+O_F(B).
\]
Central symmetry doubles this contribution, and $v=0$ contributes
no points. Since $B^{1+\sigma}=h^\sigma$, this gives exactly the
summand of \eqref{ratsecondary} associated with $\bv$.

It remains to bound the discrepancy outside the sectors.
Here $|L_{\bv}(\bx)|\gg_F\|\bx\|_\infty$ for any one of the rational
factors. As $F/L_{\bv}$ takes nonzero integral values at counted
points, their norms are $O_F(h)$. Work in signed charts $0\le x\le y$,
using $F$ for the form in each chart. The region $y\le C_F B$
contributes an error $O_F(B)$ by the boundary estimate of
Section~\ref{lattice}. Indeed after dilation by $1/B$ its boundary
lies on finitely many bounded line segments and bounded arcs of
$F=\pm1$.

In a dyadic band $RB<y\le2RB$ with $R\ge C_F$, the admissible
slopes $x/y$ lie within $O_F(R^{-n})$ of simple irrational real
roots $\alpha$ of $F(t,1)$. This follows by compactness away from
the zeros and the mean value theorem near each zero. For such a root
use the linear coordinates
\[
 \left(\frac{y}{RB},\frac{x-\alpha y}{BR^{1-n}}\right).
\]
The image is bounded and has boundary length $O_F(1)$ by monotonicity
on either side of $\alpha$, as in \eqref{cell}. Write
$d=[\Q(\alpha):\Q]$. The rational factor ensures that $2\le d\le n-1$.
For a nonzero integral vector $(a,b)$ put
$W=\max(|b|/R,R^{n-1}|a-b\alpha|)$. For $b\ne0$ the minimal
polynomial of $\alpha$ gives $|a-b\alpha|\gg_F|b|^{1-d}$, whence
\[
 W^d\ge (|b|/R)^{d-1}R^{n-1}|a-b\alpha|\gg_F R^{n-d}.
\]
The same bound holds for $b=0$ since then $W\ge R^{n-1}$.
The shortest lattice vector in the displayed coordinates therefore
has length $\gg_F R^{1/(n-1)}/B$. The discrepancy per band is
$O_F(1+B R^{-1/(n-1)})$ by the boundary estimate.
Summing up to $R\asymp_F B^{n-1}$ costs $O_F(B)$. Beyond a
sufficiently large such cutoff there are no points, and summing the
band areas $O_F(B^2R^{2-n})$ gives $O_F(B^2(B^{n-1})^{2-n})=O_F(1)$.
This proves \eqref{ratsecondary}.
\end{proof}

\subsection*{Use of AI}
OpenAI's ChatGPT and Codex assisted with the literature search and the development of the arguments.


\begin{thebibliography}{99}
\setlength{\itemsep}{2.4pt plus .4pt minus .4pt}

\bibitem{AB} S.~Akhtari and P.~Bengoechea,
Representation of integers by sparse binary forms,
\href{https://doi.org/10.1090/tran/8241}{\emph{Trans. Amer. Math. Soc.}} \textbf{374} (2021), 1687--1709.
\bibitem{Bean} M.~A.~Bean,
An isoperimetric inequality for the area of plane regions defined by binary forms,
\href{https://www.numdam.org/item/CM_1994__92_2_115_0/}{\emph{Compositio Math.}} \textbf{92} (1994), 115--131.
\bibitem{Ben} P.~Bengoechea,
Thue inequalities with few coefficients,
\href{https://doi.org/10.1093/imrn/rnaa136}{\emph{Int. Math. Res. Not. IMRN}} \textbf{2022}, no.~2, 1217--1244.
\bibitem{BS} E.~Bombieri and W.~M.~Schmidt, On Thue's equation,
\href{https://doi.org/10.1007/BF01405092}{\emph{Invent. Math.}} \textbf{88} (1987), 69--81. \href{https://doi.org/10.1007/BF01389050}{Correction}, \emph{ibid.} \textbf{97} (1989), 445.
\bibitem{ES} A.-S.~Elsenhans and M.~Stoll, Minimization of hypersurfaces,
\href{https://doi.org/10.1090/mcom/3924}{\emph{Math. Comp.}} \textbf{93} (2024), 2513--2555.
\bibitem{Ev} J.-H.~Evertse,
An improvement of the quantitative Subspace theorem,
\href{https://www.numdam.org/item/CM_1996__101_3_225_0/}{\emph{Compositio Math.}} \textbf{101} (1996), 225--311.
\bibitem{EGS} J.-H.~Evertse, K.~Gy\H ory and C.~L.~Stewart,
Mahler's work on Diophantine equations and subsequent developments,
\href{https://doi.org/10.4171/DMS/8/10}{\emph{Doc. Math.}}, Extra Volume Mahler Selecta (2019), 149--171.
\bibitem{GW} H.~G.~Grundman and D.~P.~Wisniewski, Tetranomial Thue equations,
\href{https://doi.org/10.1016/j.jnt.2013.06.005}{\emph{J. Number Theory}} \textbf{133} (2013), 4140--4174.
\bibitem{Hay} W.~K.~Hayman, Angular value distribution of power series with gaps,
\href{https://doi.org/10.1112/plms/s3-24.4.590}{\emph{Proc. London Math. Soc.}} (3) \textbf{24} (1972), 590--624.
\bibitem{Hr} P.~Hrube\v{s}, On the real $\tau$-conjecture and the distribution of complex roots,
\href{https://doi.org/10.4086/toc.2013.v009a010}{\emph{Theory Comput.}} \textbf{9} (2013), 403--411.
\bibitem{Kn} G.~Knapp, \href{https://scholarsbank.uoregon.edu/server/api/core/bitstreams/0763b708-9056-4887-b3c3-1c1fc318a6eb/content}{\emph{Polynomial root distribution and its impact on solutions
to Thue equations}}, Ph.D. thesis, University of Oregon, 2023.
\bibitem{Kn2} G.~Knapp, The number of solutions to the trinomial Thue equation,
\href{https://doi.org/10.7169/facm/2093}{\emph{Funct. Approx. Comment. Math.}} \textbf{69} (2023), 247--270.
\bibitem{Liu} J.~Liu, \href{https://scholarlypublications.universiteitleiden.nl/handle/1887/32076}{\emph{On $p$-adic decomposable form inequalities}},
Ph.D. thesis, Universiteit Leiden, 2015.
\bibitem{Ma} K.~Mahler, Zur Approximation algebraischer Zahlen. III,
\href{https://doi.org/10.1007/BF02393603}{\emph{Acta Math.}} \textbf{62} (1933), 91--166.
\bibitem{Mu} J.~Mueller, Counting solutions of $|ax^r-by^r|\le h$,
\href{https://doi.org/10.1093/qmath/38.4.503}{\emph{Quart. J. Math. Oxford Ser.}} (2) \textbf{38} (1987), 503--513.
\bibitem{Tri} J.~Mueller and W.~M.~Schmidt, Trinomial Thue equations and inequalities,
\href{https://doi.org/10.1515/crll.1987.379.76}{\emph{J. Reine Angew. Math.}} \textbf{379} (1987), 76--99.
\bibitem{MS} J.~Mueller and W.~M.~Schmidt, Thue's equation and a conjecture of Siegel,
\href{https://doi.org/10.1007/BF02392276}{\emph{Acta Math.}} \textbf{160} (1988), 207--247.
\bibitem{SSa} N.~Saradha and D.~Sharma,
Contributions to a conjecture of Mueller and Schmidt on Thue inequalities,
\href{https://doi.org/10.1007/s12044-017-0353-4}{\emph{Proc. Indian Acad. Sci. Math. Sci.}} \textbf{127} (2017), 565--584.
\bibitem{SSb} N.~Saradha and D.~Sharma,
A note on Thue inequalities with few coefficients, in
\href{https://doi.org/10.1007/978-3-319-68376-8_36}{\emph{Analytic Number Theory, Modular Forms and $q$-Hypergeometric Series}},
Springer Proc. Math. Stat. \textbf{221}, Springer, Cham, 2018, 665--675.
\bibitem{SS} N.~Saradha and D.~Sharma,
Explicit and mixed estimates for Thue inequalities with few coefficients,
\href{https://doi.org/10.5486/PMD.2026.10249}{\emph{Publ. Math. Debrecen}} \textbf{108} (2026), 355--399.
\bibitem{Sc} W.~M.~Schmidt, Thue equations with few coefficients,
\href{https://doi.org/10.2307/2000791}{\emph{Trans. Amer. Math. Soc.}} \textbf{303} (1987), 241--255.
\bibitem{Si} C.~L.~Siegel, \"Uber einige Anwendungen diophantischer Approximationen,
\emph{Abh. Preu\ss. Akad. Wiss. Phys.-Math. Kl.} (1929), no.~1.
\bibitem{St91} C.~L.~Stewart,
On the number of solutions of polynomial congruences and Thue equations,
\href{https://doi.org/10.1090/S0894-0347-1991-1119199-X}{\emph{J. Amer. Math. Soc.}} \textbf{4} (1991), 793--835.
\bibitem{St} C.~L.~Stewart,
On the number of solutions of decomposable form inequalities,
\href{https://arxiv.org/abs/2410.01097}{arXiv:2410.01097}, 2024.
\bibitem{SX} C.~L.~Stewart and S.~Y.~Xiao, On the representation of integers by binary forms,
\href{https://doi.org/10.1007/s00208-019-01855-y}{\emph{Math. Ann.}} \textbf{375} (2019), 133--163.
\bibitem{Thomas} E.~Thomas, Counting solutions to trinomial Thue equations:
a different approach, \href{https://doi.org/10.1090/S0002-9947-00-02437-5}{\emph{Trans. Amer. Math. Soc.}} \textbf{352} (2000), 3595--3622.
\bibitem{Thue} A.~Thue, \"Uber Ann\"aherungswerte algebraischer Zahlen,
\href{https://doi.org/10.1515/crll.1909.135.284}{\emph{J. Reine Angew. Math.}} \textbf{135} (1909), 284--305.
\bibitem{Thu} J.~L.~Thunder,
On Thue inequalities and a conjecture of Schmidt,
\href{https://doi.org/10.1006/jnth.1995.1073}{\emph{J. Number Theory}} \textbf{52} (1995), 319--328.
\bibitem{Cubic} J.~L.~Thunder, On cubic Thue inequalities and a result of Mahler,
\href{https://doi.org/10.4064/aa-83-1-31-44}{\emph{Acta Arith.}} \textbf{83} (1998), 31--44.
\bibitem{Thunder} J.~L.~Thunder, Decomposable form inequalities,
\href{https://annals.math.princeton.edu/2001/153-3/p07}{\emph{Ann. of Math.}} (2) \textbf{153} (2001), 767--804.
\bibitem{Thunder1} J.~L.~Thunder, Inequalities for decomposable forms of degree
$n+1$ in $n$ variables, \href{https://doi.org/10.1090/S0002-9947-02-03038-6}{\emph{Trans. Amer. Math. Soc.}} \textbf{354} (2002), 3855--3868.
\bibitem{Thunder2} J.~L.~Thunder,
Asymptotic estimates for the number of integer solutions to decomposable form inequalities,
\href{https://doi.org/10.1112/S0010437X04001265}{\emph{Compos. Math.}} \textbf{141} (2005), 271--292.

\end{thebibliography}
\end{document}